\documentclass[11pt]{article}
\usepackage[a4paper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,microtype}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{cite,enumitem,graphicx}
\usepackage[hidelinks]{hyperref}
\usepackage[nameinlink,noabbrev,capitalise]{cleveref}
\hypersetup{pdftitle={The Novikov conjecture for all groups},pdfauthor={Qiyuan Gu}}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{plain}
\Crefname{definition}{Definition}{Definitions}
\Crefname{section}{Section}{Sections}
\numberwithin{equation}{section}

\newcommand{\C}{\mathbb C}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\K}{\mathcal K}
\newcommand{\LL}{\mathbf L}
\newcommand{\LQ}{\mathbf L_{\Q}}
\newcommand{\KK}{\mathrm{KK}}
\newcommand{\Or}{\mathrm{Or}}
\newcommand{\Fin}{\mathrm{Fin}}
\newcommand{\cF}{\mathcal F}
\newcommand{\cP}{\mathcal P}
\newcommand{\cJ}{\mathcal J}
\newcommand{\cI}{\mathcal I}
\newcommand{\sh}{\sharp}
\newcommand{\trp}{\mathsf t}
\newcommand{\ud}{\mathrm d}
\newcommand{\one}{\mathbf 1}
\newcommand{\univ}[1]{\underline E{#1}}
\newcommand{\eps}{\varepsilon}
\newcommand{\btheta}{\vartheta}
\newcommand{\red}{\mathrm{red}}
\newcommand{\row}{\mathrm{row}}
\newcommand{\dom}{\mathrm{dom}}
\newcommand{\degree}{\operatorname{deg}}
\DeclareMathOperator{\diag}{diag}
\DeclareMathOperator{\im}{im}
\DeclareMathOperator{\prop}{prop}
\DeclareMathOperator{\Ind}{Ind}
\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\fib}{fib}
\DeclareMathOperator{\aug}{aug}
\DeclareMathOperator{\ev}{ev}
\DeclareMathOperator*{\colim}{colim}
\newcommand{\br}[2]{[#1,#2]_{\mathrm{gr}}}
\newcommand{\crz}[2]{\ell^1(#1,#2)}
\allowdisplaybreaks[2]
\title{The Novikov conjecture for all groups}
\author{Qiyuan Gu\thanks{University of Chicago, Chicago, IL, USA. Email: \texttt{phoenix1203@uchicago.edu}.}}
\date{}

\begin{document}
\maketitle
\begin{abstract}
We prove the homotopy invariance of higher signatures for every discrete group. For a countable discrete group $G$, assembly over the finite subgroups followed by completion computes the rational projective $L$-theory of $\ell^1G$. To transfer a Hermitian form we use differential forms on simplices of $G$-valued step functions. Each group element acts by translation on one factor and by inverse translation in the opposite algebra on the other. A polynomial construction gives an orthogonal projection that differs from a scalar projection by an integral operator in both variables. Finite partitions of the simplices yield self-adjoint almost idempotents of small propagation and recover twice the original Witt class. We also obtain invariance of Weinberger's equivariant higher signatures for finite groups and of higher signatures for ANR rational homology manifolds. For a closed connected aspherical ANR integral homology manifold, the fundamental group determines the Quinn index.
\end{abstract}

\section{Introduction}

Hirzebruch's signature theorem~\cite[Hauptsatz~8.2.2]{Hir} identifies the signature of a closed oriented smooth $4k$-manifold $M$ with $\langle L_k(M),[M]\rangle$. The intersection form is a homotopy invariant, whereas the rational Pontryagin classes entering the $L$-polynomial can vary within a homotopy type~\cite{Ros}. Novikov proved their topological invariance~\cite{NovTop}. He also found a signature in dimension $4k+1$. For $f\colon M^{4k+1}\to S^1$ smooth, a regular fibre has signature $\langle f^*u\smile L_k(M),[M]\rangle$, where $u$ generates $H^1(S^1;\Z)$. A homotopy equivalence over the circle need not induce one on the fibres, yet their signatures agree by Novikov's cyclic covering argument~\cite[Section~3, Corollary~1]{NovCyc}.

In 1970 Novikov~\cite[Section~11, Problem~1]{Nov70} asked how to recover the classes $f_*(L_i(M)\cap[M])$ for a classifying map $f\colon M\to BG$ from a signature over the group ring. Their pairings with rational cohomology classes $x$ are the \emph{higher signatures}
\[
 \operatorname{sign}_x(M,f)=\langle f^*x\smile L_i(M),[M]\rangle .
\]

\begin{theorem}[Novikov conjecture]\label{thm:main}
Let $G$ be a discrete group, let $\psi\colon M'\to M$ be an orientation-preserving homotopy equivalence of closed oriented topological $d$-manifolds and let $f\colon M\to BG$ be continuous. For every integer $0\le i\le d/4$ and every $x\in H^{d-4i}(BG;\Q)$,
\[
 \operatorname{sign}_x(M',f\circ \psi)=\operatorname{sign}_x(M,f).
\]
\end{theorem}

For connected aspherical $M$ this gives $\psi^*L_i(M)=L_i(M')$ and $\psi^*p_i(M)=p_i(M')$ rationally for every $i$, as predicted by the Borel rigidity conjecture~\cite[Section~7, Remark~7.4]{LueAsp}.

\subsection{Assembly}

Wall's surgery obstruction~\cite{Wall} compares two manifolds. Mishchenko's symmetric signature~\cite{Mis70} is defined on the Poincar\'e complex of one universal cover. The surgery formulation of Novikov's conjecture asks for rational injectivity of projective $L$-theory assembly from $BG$ over $\Z$~\cite[Proposition~1.53]{LR}. Bartels and L\"uck~\cite[Theorem~B]{BL} obtained this injectivity for hyperbolic groups and for groups acting properly, isometrically and cocompactly on finite-dimensional $\mathrm{CAT}(0)$ spaces.

The analytic approach uses the signature operator. Lusztig~\cite{Lus} recovered higher signatures for products of degree-one classes from a family index on a torus. Mishchenko~\cite{Mis74} treated nonpositively curved targets and Kasparov~\cite{Kas} treated discrete subgroups of connected Lie groups. Rational injectivity of $K_*(BG)\to K_*(C_r^*G)$ suffices~\cite[Theorem~7.11]{BCH}. The coarse methods of Yu~\cite{Yu} and Skandalis, Tu and Yu~\cite{STY} yield this injectivity for countable groups coarsely embeddable in Hilbert space, including all countable linear groups~\cite{GHW}. For surveys see~\cite{FRR,Ros,LS}.

The two injectivity statements differ even for torsion-free groups. In the examples of OpenAI~\cite[Theorem~1.1]{OAIbc} a torus Dirac class of infinite order maps to zero in $K_0(C_r^*G)$, although Farrell--Jones holds~\cite[Theorem~6.5]{LS}. We work with the intermediate completion $\C G\to\ell^1G\to C_r^*G$. The $\ell^1$ norm allows us to sum absolutely over factorizations $g=g_0\cdots g_m$ while retaining the partial products $g_0\cdots g_i$.

Write $\LL(R)$ for the projective $L$-theory spectrum of a ring with involution, $L_j(R)=\pi_j\LL(R)$ and $\LQ(R)=\LL(R)\otimes\Q$. For rings with $1/2$, $L_0(R)$ is the Witt group of nonsingular Hermitian forms on finitely generated projective right modules. For a family $\mathcal H$ of subgroups, $E_{\mathcal H}G$ has contractible fixed sets for subgroups in $\mathcal H$ and empty fixed sets otherwise. For the finite subgroups we write $\univ G$. With $\Or(G)$ the orbit category, we use Davis--L\"uck homology~\cite{DL} with coefficients in the $\Or(G)$-spectrum $\LL^R(G/H)=\LL(RH)$, using inversion on $H$ and conjugation on $\C$.

\begin{theorem}\label{thm:assembly}
For every countable discrete group $G$ and every $j\in\Z$, the composite of assembly and extension of scalars
\[
 H^G_j(\underline EG;\LL^\C)\otimes\Q
 \longrightarrow L_j(\C G)\otimes\Q
 \longrightarrow L_j(\ell^1G)\otimes\Q
\]
is an isomorphism.
\end{theorem}

Thus assembly into $L_j(\C G)$ is rationally split injective. For torsion-free $G$ the source is $\bigoplus_{k\in\Z}H_{j-2k}(BG;\Q)$ by the computation of $\LQ(\C)$~\cite[Theorem~C]{LN}.

The applications to higher signatures use the following consequence of \cref{thm:assembly}. For countable $G$ and any family $\mathcal H$ of finite subgroups the map
\begin{equation}\label{eq:family}
 A_{\mathcal H}\colon H_j^G(E_{\mathcal H}G;\LL^\Q)\otimes\Q
 \longrightarrow L_j(\Q G)\otimes\Q
\end{equation}
is injective. Indeed, by the equivariant Chern character of L\"uck~\cite[Theorems~0.1 and~0.2, Example~1.5]{LueCh}, passage to $\univ G$ includes the summands indexed by conjugacy classes of $H\in\mathcal H$. For such $H$ both fixed sets are contractible proper $C_G(H)$-spaces, so their quotients by the centralizer have the rational homology of $BC_G(H)$.

On finite stabilizers extension from $\Q$ to $\R$ induces a rational equivalence in $L$-theory~\cite[Proposition~22.33]{Ran}, hence also on proper equivariant homology by cellular induction. Complexification there is rationally split injective. Restricting scalars and taking the real part of the form commutes with induction and recovers two copies of the original form in the basis $1,i$. By naturality, if a class dies under \eqref{eq:family}, its image under the isomorphism of \cref{thm:assembly} is zero. These injections prove the claim.

\begin{proof}[Proof of \cref{thm:main} from \cref{thm:assembly}]
It suffices to take $M$ connected and $f$ the classifying map of its universal cover, since every map to a $K(G,1)$ factors through this map up to homotopy. The group $\pi_1M$ is countable. For the trivial family, \eqref{eq:family} is the classical assembly from $H_d(B\pi_1M;\LL(\Q))\otimes\Q$~\cite[Remark~2.5]{LR}. By Ranicki~\cite[Proposition~24.3 and proof of Proposition~24.5]{Ran}, $f_*[M]_L$ has components $f_*(L_i(M)\cap[M])$ and assembles to the symmetric signature. Its homotopy invariance and \eqref{eq:family} give the assertion.
\end{proof}

For a complex $G$-$C^*$-algebra $(A,\alpha)$ the crossed product $\crz{G}{A}$ consists of sums $\sum a_g[g]$ with norm $\sum\|a_g\|<\infty$ and operations
\begin{equation}\label{eq:convolution}
 (a[g])(b[k])=a\alpha_g(b)[gk],
 \qquad (a[g])^*=\alpha_{g^{-1}}(a^*)[g^{-1}].
\end{equation}
For a complex algebra $I$ with involution we use the split augmentation $\aug\colon I^+=I\oplus\C\to\C$, with scalar section $\iota$, and take $\LL(I)=\fib(\LL(I^+)\to\LL(\C))$~\cite[Definition~2.7 and the following remark]{LN}. In \cref{sec:assembly} the Meyer--Nest decomposition~\cite{MN} reduces \cref{thm:assembly} to the following vanishing result.

\begin{theorem}\label{thm:vanishing}
Let $G$ be a countable discrete group and $A$ a separable complex $G$-$C^*$-algebra. If $\LQ(\crz{H}{A})=0$ for every finite subgroup $H\le G$, then $\LQ(\crz{G}{A})=0$.
\end{theorem}

\subsection{The Hermitian transfer}

Every nonempty finite subset of $G$ has finite stabilizer under left translation. If such sets $S_i$ label the rows of a matrix and a coefficient at $g$ in entry $(i,k)$ can occur only when $S_i=gS_k$, the matrix splits into blocks over finite stabilizers. We first construct matrices labelled by probabilities $z_i$ for which $z_i$ and $gz_k$ are close. A gap after the $j$th largest mass makes the set of the first $j$ points stable under small perturbations. Since the gap can occur at different indices in different rows, \cref{lem:cut} uses one Bott factor for each possible $j$.

For $I=\crz{G}{A}$ put $B=I^+$. We include the scalar part at $1\in G$ and use the sum norm on $M_{d_c}(B)$ with the $C^*$ matrix norms on coefficients. For probabilities $z_i$ on $G$ the propagation of $a$ is
\begin{equation}\label{eq:prop}
 \prop_z(a)=\sup\{\|z_i-gz_k\|_1:a_{ik}(g)\ne0\},
\end{equation}
with empty supremum zero.

The $L$-theory transfer of Bartels and L\"uck~\cite[Section~10]{BL} uses the multiplicative hyperbolic form on a complex and its dual. We use the same graded flip to pair two factors. On a finite $\Z/2$-graded index set $\mathcal X$ the pairing is
\begin{equation}\label{eq:pairing}
 J(e_x\otimes e_y\otimes v)=(-1)^{\deg x\,\deg y}e_y\otimes e_x\otimes J_c v,
\end{equation}
where $J_c=J_c^*=J_c^{-1}$. We write $a^\sh=J_{\rm in}a^*J_{\rm out}$ for adjoints with such pairings. The second factor acts by transpose. Accordingly, with $\|\cdot\|_{\row}$ the maximum absolute row sum, we use
\begin{equation}\label{eq:pinorm}
 \|T\|_{\dom}=\inf\sum_i\|\mathsf L_i\|_{\row}\|\mathsf R_i\|_{\row},\qquad
 \|T_{x\widehat y,\widehat x y}\|\le\sum_i \mathsf L_i(x,\widehat x)\mathsf R_i(y,\widehat y),
\end{equation}
over nonnegative matrices on $\mathcal X$. This is Fremlin's positive projective tensor norm of the array of block norms in the indicated order~\cite[Theorem~1E and Corollary~1G]{Fre}. The adjoint exchanges the factors isometrically, and products have majorants $\mathsf L_i\mathsf L'_j,\mathsf R'_j\mathsf R_i$, giving submultiplicativity. Diagonal cutoffs of modulus at most one and deletion of group coefficients are contractive.

For $p^2=p=p^\sh$, $[p,J]$ denotes the Witt class of $J$ on $\im p$. When $4\|v^2-v\|<1$ the binomial series gives the idempotent~\cite[Proposition~2.2]{OAIbass}
\begin{equation}\label{eq:correct}
 \mathfrak p(v)=\tfrac12+(v-\tfrac12)\big(1+4(v^2-v)\big)^{-1/2}.
\end{equation}

\begin{theorem}[Hermitian transfer]\label{thm:transfer}
Let $G$ be a finitely generated discrete group and $A$ a separable complex $G$-$C^*$-algebra. Given a nonsingular Hermitian form $b$ on a finitely generated projective right $B$-module, there are $d_c,J_c$ as above and an integer $m_0$ with the following property.

For every sufficiently large integer $n$ there is a finite graded set $\mathcal X_n$, with a probability $\mu_x$ on $G$ supported on at most $m_0$ points for each $x\in \mathcal X_n$. At the positions $z_{xy}=(\mu_x+\mu_y)/2$ there is a matrix $w_n=w_n^\sh$ with blocks in $M_{d_c}(B)$ such that
\begin{equation}\label{eq:tcontrol}
 \prop_z w_n\longrightarrow0,\qquad
 \|w_n\|_{\dom}\le e^{O(n)},\qquad
 \|w_n^2-w_n\|_{\dom}\le e^{-\omega(n)}.
\end{equation}
There is a self-adjoint scalar projection $E_0$ of propagation zero for which
\begin{equation}\label{eq:tclass}
 [\mathfrak p(w_n),J]-[E_0,J]=2[b]\qquad\text{in } L_0(B).
\end{equation}
Here $e^{-\omega(n)}$ means $o(e^{-cn})$ for every fixed $c>0$.
\end{theorem}

In \cref{sec:operators} the two factors correspond to step functions $[-1,0]\to G$. We append labelled intervals in opposite orders on the two factors and restrict each function to the last unit interval. Once the appended length reaches one, this restriction is independent of the original function. A cutoff on the sum of the lengths ensures this independence on at least one factor in each error term. To approximate the two kernels by matrices on a common finite partition, we need this independence on both factors. The polynomial construction of \cref{prop:projection} achieves this for the difference of two projections. In \cref{sec:finite} we compute the Witt class at the flat connection and obtain small propagation at the other endpoint. \Cref{sec:connection,sec:estimates} give the connection and the estimates on its transport and curvature.

The public repository \url{https://github.com/FireflySentinel/novikov-conjecture} contains a Lean formalization of the proof.

\subsection{Group actions and homology manifolds}

Let a finite group $F$ act continuously by orientation-preserving homeomorphisms on a connected closed oriented topological $d$-manifold $M$. Put $X=\widetilde M$. The pairs $(s,\widetilde s)$ with $s\in F$ and $\widetilde s$ a lift of $s$ to $X$ form an extension $\Pi$ of $F$ by the deck group $\Gamma=\pi_1M$. The stabilizers on $X$ lie in $\mathcal H_\Gamma=\{H\le\Pi:H\cap\Gamma=1\}$, a family of finite subgroups since each embeds in $F$.

Weinberger~\cite[Section~6.7]{Wei} disassembles the projective symmetric signature of $M_F=EF\times_F M$ over $M/F$ with local spectra $\LL(\Q\Pi_x)$ at the images of $x\in X$. A partition of unity on $M/F$ subordinate to slices gives a $\Pi$-map $X\to E_{\mathcal H_\Gamma}\Pi$ in the join model. Changing control along it gives the equivariant higher signature
\[
 \Delta_\Pi(M)\in H_d^\Pi(E_{\mathcal H_\Gamma}\Pi;\LL^\Q)\otimes\Q,
 \qquad A_{\mathcal H_\Gamma}\Delta_\Pi(M)=\sigma^*(M_F).
\]
Forgetting control is \eqref{eq:family} since the transport groupoid of $\Pi/H$ is equivalent to $H$ and the structure maps are induction and conjugation. The quotient of $E_{\mathcal H_\Gamma}\Pi$ by $\Gamma$ is an $F$-space modelling $B\Gamma$ even when $\Gamma$ has torsion. The class on $\univ\Pi$ is the image of $\Delta_\Pi(M)$ under change of family.

\begin{corollary}[Equivariant higher signatures for finite groups]\label[corollary]{cor:eq}
Let $M'$ be another such $F$-manifold with group of lifts $\Pi'$. If an $F$-map $h\colon EF\times M'\to M$ restricts on each slice to an orientation-preserving homotopy equivalence, then the induced identification of extensions carries $\Delta_{\Pi'}(M')$ to $\Delta_\Pi(M)$. This includes oriented pseudoequivalences, i.e.\ $F$-maps $M'\to M$ that are ordinary oriented homotopy equivalences.
\end{corollary}
\begin{proof}
The map $[e,m]\mapsto[e,h(e,m)]$ is a fibrewise homotopy equivalence over $BF$. It identifies $\Pi'=\pi_1(M'_F)$ with $\Pi=\pi_1(M_F)$ and preserves the orientation induced by $[M]/|F|$ from the fibre. The symmetric signatures therefore agree. Now \eqref{eq:family} applies since $\Pi$ is countable.
\end{proof}

We consider closed homology manifolds that are finite-dimensional metrizable absolute neighbourhood retracts (ANRs). For connected $Y$ the group $\pi_1Y$ is countable, and we write $c\colon Y\to B\pi_1Y$ for the classifying map of its universal cover. If $Y$ is an oriented rational homology $d$-manifold, the signature on $L_{4i}(\Q)$ gives the components $\mathcal L_{d-4i}(Y)$ of its controlled symmetric signature $[Y]_L\in H_d(Y;\LL(\Q))\otimes\Q$. By Weinberger~\cite[Sections~5.3 and~5.6]{Wei},
\[
 A_{\{1\}}(c_*[Y]_L)=\sigma^*(Y)\quad\text{in }L_d(\Q[\pi_1Y])\otimes\Q.
\]
On topological manifolds $\mathcal L_{d-4i}(Y)=L_i(Y)\cap[Y]$. A connected integral homology manifold $Y$ has a local index $I(Y)\in1+8\Z$ defined by Quinn~\cite[Theorem~1.1]{Qui87}. For $d\ge4$, $Y$ admits a manifold resolution if and only if $I(Y)=1$.

\begin{corollary}[ANR homology manifolds]\label[corollary]{cor:anr}
Let $\psi\colon Y'\to Y$ be an orientation-preserving homotopy equivalence of closed oriented ANR rational homology $d$-manifolds. For any discrete group $G$, continuous map $f\colon Y\to BG$ and integer $0\le i\le d/4$,
\[
 (f\circ\psi)_*\mathcal L_{d-4i}(Y')=f_*\mathcal L_{d-4i}(Y)
 \quad\text{in } H_{d-4i}(BG;\Q).
\]
For a connected closed ANR integral homology $d$-manifold $Y$ with orientation character $w$, the homotopy type determines $I(Y)$ if $c_*[Y]\ne0$ in $H_d(B\pi_1Y;\Q^w)$. In particular, for aspherical $Y$ the fundamental group determines $I(Y)$, as anticipated by Quinn~\cite[Section~1]{Qui06}.
\end{corollary}
\begin{proof}
On each component the lift of $\psi$ preserves the rationalized symmetric signature, since rescaling an orientation by $a\in\Q_{>0}$ acts by $\langle a\rangle=1$ in $L_0(\Q)\otimes\Q$. As in the proof of \cref{thm:main}, \eqref{eq:family} gives the result for $c$ and hence for $f$.

For connected oriented integral homology manifolds we have
\begin{equation}\label{eq:quinn}
 \mathcal L_d(Y)=I(Y)[Y].
\end{equation}
For a connected open set $U$ with nullhomotopic inclusion in $Y$, the positive generator of $H^d_c(U;\Z)$ is represented by a degree-one map $q\colon Y\to S^d$ constant off $U$. A trivialization of the Spivak fibration over $U$ makes $q$ a proper normal map over $\R^d$~\cite[Sections~3.2 and~4.1]{Qui83}. The coefficient of $[Y]$ in $\mathcal L_d(Y)$ is the signature of the desuspension of the reduced part of $q_*[Y]_L$. Crossing first with $\mathbb{CP}^2$ shifts the calculation to $L_4(\Q)\otimes\Q$ without changing this signature. The $d$ successive Mayer--Vietoris boundaries split the controlled complex along the coordinate hyperplanes~\cite[Proposition~7.2]{RY}. After symmetrization the relative complex of the normal map represents the source minus the target. The surgery kernel obtained by these splittings has signature $I(Y)-1$ by Quinn~\cite[Section~4, pp.~289--290]{Qui87}. The target contributes $\operatorname{sign}(\mathbb{CP}^2)=1$, proving~\eqref{eq:quinn}.

Taking $f=c$ and $i=0$ gives $(I(Y')-I(Y))c_*[Y]=0$. For nonorientable $Y$, transfer sends $c_*[Y]$ to the image of the fundamental class of the orientation cover in $H_d(B(\ker w);\Q)$. This image is nonzero since projection back multiplies by two. A homotopy equivalence lifts to an oriented homotopy equivalence of the covers, and the index is local~\cite[Theorem~1.1(a)]{Qui87}. For aspherical $Y$, $c$ is a homotopy equivalence.
\end{proof}

\section{Reduction to finite subgroups}\label{sec:assembly}

\subsection{Rational \texorpdfstring{$L$}{L}-theory of Banach algebras}

\begin{lemma}\label[lemma]{lem:Banach}
On complex Banach algebras with continuous involution, $\LQ$ is homotopy invariant, takes short exact sequences to fibre sequences and is invariant under matrix corners. If $(B_i)$ is a directed family of closed $*$-subalgebras with dense union in $B$, the natural map $\colim_i\LQ(B_i)\to\LQ(B)$ is an equivalence.
\end{lemma}
\begin{proof}
Homotopy invariance and excision are~\cite[Proposition~3.2]{LNS} and~\cite[Corollary~4.5]{LN}, respectively, applied to unitizations. Morita invariance for the unitization and the scalars then gives matrix invariance for the ideal.

For continuity we use the perturbation formulas of~\cite[pp.~2384, 2386]{Tal}. In the unitizations every form is a summand of a free hyperbolic form~\cite[proof of Corollary~A.2]{Sch}. Its projection can be approximated by a self-adjoint matrix over some $B_i^+$. Applying \eqref{eq:correct} along the segment between them gives a homotopy to a projection over $B_i^+$. Conversely, after clearing denominators, equality of classes is witnessed by an isometry after hyperbolic stabilization. The added projectives descend by the same approximation of ordinary idempotents. For the stabilized projections $p,q$ we approximate the isometry by a rectangular matrix $v=qvp$ over some $B_i^+$. For a sufficiently close approximation, $v^\sh v$ and $vv^\sh$ are invertible in their respective corners. Then $v(v^\sh v)^{-1/2}$ is an isometry onto $\im q$. Taking augmentation kernels gives continuity in degree zero. The cone sequence and periodicity give all degrees since the union remains dense after suspension.
\end{proof}

\subsection{Assembly with coefficients}

For a countable $G$-set $S$ the transport groupoid has objects $s\in S$ and arrows $g\colon s\to gs$~\cite[Section~2]{DL}. Since an orbit map can identify objects, we complete each morphism space separately. For a unital coefficient algebra $R$ the resulting category $\mathcal T^G_R(S)$ has morphisms $\ell^1(\{g:gs=t\},R)$ from $s$ to $t$, with operations \eqref{eq:convolution}. Maps of $G$-sets preserve labels and coefficients. Taking the additive idempotent completion with conjugate transpose duality, we put
\[
 E^G_A(S)=\fib\big(\LQ(\mathcal T^G_{A^+}(S))\longrightarrow
 \LQ(\mathcal T^G_{\C}(S))\big),\qquad
 E^G_A(G/H)\simeq\LQ(\crz{H}{A}).
\]
The equivalence on $G/H$ follows by restricting to the single object $H$ and applying excision. Disjoint unions give coproducts by additivity and preservation of filtered colimits~\cite[Corollary~4.4.5]{CDH}.

Let $\mathcal O_{\Fin}$ be the full subcategory of $\Or(G)$ on orbits with finite stabilizers. In the homotopy colimit description~\cite[Section~6.4, Remark~6.11]{LR}, assembly is
\begin{equation}\label{eq:ellassembly}
 \colim_{S\in\mathcal O_{\Fin}}E^G_A(S)\longrightarrow E^G_A(G/G).
\end{equation}
For $A=\C$ the fibre is $\LQ(\mathcal T^G_\C(S))$ by the unitization splitting. Inclusion of finitely supported morphisms is an equivalence on finite stabilizers and gives completion at $G/G$, so \eqref{eq:ellassembly} induces the map of \cref{thm:assembly}.

\begin{proposition}\label[proposition]{prop:ind}
If $H\le G$ is finite and $A_H$ is a separable $H$-$C^*$-algebra, then \eqref{eq:ellassembly} is an equivalence for $A=\Ind_H^G A_H$.
\end{proposition}
\begin{proof}
Inclusion of $H$-arrows and of coefficients as functions supported on $H$, extended unitally, gives a natural map
\begin{equation}\label{eq:indcorner}
 E^H_{A_H}(\Res^G_H S)\longrightarrow E^G_{\Ind_H^G A_H}(S).
\end{equation}
To show that this map is an equivalence we pass to the $\ell^1$-sum over arrows with nonunital coefficients. Indeed, on finitely many objects the endomorphisms of their sum give a matrix algebra of arrows, and excision identifies the fibre with the theory of the corresponding ideal. Enlarging the object set gives corner inclusions with dense union, so \cref{lem:Banach} applies.

An induced coefficient $a$ satisfies $a(uh)=h^{-1}a(u)$. Decomposing its values at the target over $G/H$ gives objects $(s,uH)$ and arrows from $(s,uH)$ to $(gs,guH)$, with at most $|H|$ arrows between any two objects. The full subalgebras on finite sets of objects have dense union, by truncating first the original arrows and then the functions on cosets, which vanish at infinity. Each finite set can be enlarged to contain one object $(t,H)$ in every component it meets. Translation to $(t,H)$ identifies the block of that component with matrices over the endomorphism algebra of $(t,H)$. The objects with second coordinate $H$ thus give a nonempty matrix corner in each block. Their inclusion induces an equivalence by \cref{lem:Banach}, and in the colimit it is \eqref{eq:indcorner}.

By the change-of-groups formula~\cite[proof of Proposition~4.2]{BR} for functors taking disjoint unions to coproducts, \eqref{eq:ellassembly} is now $H$-assembly on $\Res^G_H\univ G$. This space is $H$-contractible since $H$ is finite.
\end{proof}

\begin{proof}[Proof of \cref{thm:assembly} from \cref{thm:vanishing}]
The homotopy groups of the cofibre of \eqref{eq:ellassembly} are homological functors on $\KK^G$ preserving countable sums. We check Meyer's criterion~\cite[Theorem~6.6]{Mey} orbitwise, since colimits of spectra commute with finite limits. The $\ell^1$ crossed product preserves homotopies and short exact sequences~\cite[proofs of Propositions~1.4 and~2.14]{Par}. For a unitary representation $\lambda$ on $V$, the isometric $*$-isomorphism $a[g]\mapsto a(\lambda_g\otimes1)[g]$ untwists $\operatorname{Ad}\lambda\otimes\alpha$ on $\K(V)\otimes A$ to $1\otimes\alpha$ and respects inclusions of summands. Stability and preservation of sums follow from \cref{lem:Banach} by density of finite matrix corners and finite subsums.

In Paravicini's comparison~\cite[proof of Proposition~2.14]{Par}, the map from the crossed product of the cone on $A$ to the cone on $\crz{G}{A}$ has contractible source and target and induces the identity on quotients. Hence by excision
\begin{equation}\label{eq:suspension}
 \crz{G}{C_0(\R,A)}\longrightarrow C_0(\R,\crz{G}{A})
\end{equation}
induces an equivalence on $\LQ$. Pullback along an equivariant homomorphism into $A$ gives the comparison for mapping cones, hence exactness on cone triangles~\cite[Section~2.1]{MN}.

By the localization criterion of Meyer and Nest~\cite[Section~5, after Theorem~5.2]{MN}, it suffices to show that the cofibre vanishes on compactly induced and on weakly contractible algebras. The first case is \cref{prop:ind}. In the second, restriction to every finite $H$ is zero in $\KK^H$. Thus the source of \eqref{eq:ellassembly} vanishes orbitwise, and the target vanishes by \cref{thm:vanishing}.
\end{proof}

\section{Hermitian transfer and finite stabilizers}\label{sec:cut}

Each position $z_i$ in \cref{thm:transfer} is a probability on $G$ supported on at most $m_{\rm B}=2m_0$ points. For any such probability $z$, list its masses in decreasing order as $z(j)$, padding with zeros. Let $S_j(z)$ consist of the $j$ points of largest mass, breaking ties arbitrarily and taking all of $G$ if $|G|<j$. Put
\[
 \Delta_j(z)=j\big(z(j)-z(j+1)\big),\quad 1\le j\le m_{\rm B},\qquad
 \delta=\frac{1}{20m_{\rm B}}.
\]
Then $\sum_j\Delta_j(z)=1$, $|\Delta_j(z)-\Delta_j(gw)|\le 2j\|z-gw\|_1$, and $S_j(z)=gS_j(w)$ whenever $2j\|z-gw\|_1<\Delta_j(z)$. We shall use the gaps $\Delta_j(z_i)$ to translate the clutching functions in row $i$.

Let $\beta$ be the class of a Hermitian line bundle of degree one on $S^2$ minus the trivial line, with orientation fixed by the clutching map below. For any unital complex Banach $*$-algebra $B$, exterior product with $\beta$ gives
\begin{equation}\label{eq:bott}
 L_0(B)\otimes\Q \ \xrightarrow{\ \cong\ }\
 \widetilde L_0(C(S^2,B))\otimes\Q .
\end{equation}
The two cone sequences identify the kernel of evaluation at infinity with $\pi_2\LQ(B)$ and exterior product with the action of $\beta\in\pi_2\LQ(\C)$~\cite[Section~2]{LNS}. The multiplicative comparison with complex $K$-theory sends projections to their positive forms, hence the Bott generator to $\beta$~\cite[Theorem~C, proof of Theorem~2.8 and Corollary~2.11]{LN}. Thus $\beta$ is invertible in $\pi_*\LQ(\C)$.

For clutching and again in \cref{sec:algebra}, we use the following polynomial isometry for indefinite forms.

\begin{lemma}\label[lemma]{lem:column}
Let $a\colon E_1\to E_2$ be a map of nonsingular Hermitian modules with adjoint $a^\dagger$. Put $r_a=1-a^\dagger a$ and $s_a=1-aa^\dagger$. Write $-E_2$ for $E_2$ with its form negated. Then
\begin{equation}\label{eq:columniso}
 \mathcal W(a)=
 \begin{pmatrix}r_a\\ ar_a/2\\ a(1+r_a/2)\end{pmatrix}
 \colon E_1\longrightarrow E_1\oplus(-E_2)\oplus E_2
\end{equation}
is an isometry. Modulo the ideal generated by $r_a,s_a$ in $\operatorname{End}(E_1\oplus E_2)$, its range projection is the third coordinate projection $e_3$.
\end{lemma}
\begin{proof}
We have $\mathcal W^\dagger\mathcal W=r_a^2+(1-r_a)((1+r_a/2)^2-r_a^2/4)=1$. Modulo the ideal the column is $(0,0,a)^\trp$ and $aa^\dagger=1$.
\end{proof}

Write $\Sigma=(S^2)^{m_{\rm B}}$, with each sphere the one-point compactification of the plane with coordinates $(\xi_j,t_j)$. Let $\Sigma_0$ be the union of the sets where some sphere coordinate is infinite or all $t_j\le6\delta$. The subscript $\red$ denotes reduction in every factor by subtracting the value at infinity.

\begin{lemma}[Bott multiplication with support conditions]\label[lemma]{lem:cut}
Let $v_n=v_n^\sh$ be matrices over $B$ at the positions of \cref{thm:transfer}, with pairing~\eqref{eq:pairing}. Suppose that
\[
 \|v_n\|_{\dom}\le e^{O(n)},\qquad
 \|v_n^2-v_n\|_{\dom}\le e^{-\omega(n)},\qquad
 \prop_z v_n\longrightarrow0.
\]
For all sufficiently large $n$ there is a projection $p_{\rm B}$ over $C(\Sigma,B)$, self-adjoint for a direct sum $J'$ of copies of $J$ and $-J$, such that
\[
 [p_{\rm B},J']_{\red}=\beta^{m_{\rm B}}[\mathfrak p(v_n),J]
 \qquad\text{in } L_0(C(\Sigma,B))\otimes\Q.
\]
Each copy inherits the original positions. At every finite point of $\Sigma$ and for every $j$ with $t_j\ge6\delta$,
\begin{equation}\label{eq:match}
 (p_{\rm B})_{ik}(g)\ne0\quad\Longrightarrow\quad S_j(z_i)=gS_j(z_k).
\end{equation}
On $\Sigma_0$ the entries of $p_{\rm B}$ are scalar.
\end{lemma}
\begin{proof}
Starting with $v=v_n$, we introduce the sphere factors successively. A parameter $\lambda\in[0,1]$ moves the centre of the $j$th cutoff in row $i$ from $0$ to $\Delta_j(z_i)$. We compute the class at $\lambda=0$ and verify \eqref{eq:match} at $\lambda=1$.

Let $\upsilon\colon\R\to S^1$ be a continuous loop of winding number one, equal to one outside a compact interval. Choose continuous functions $\chi_0,\eta$ with values in $[0,1]$ satisfying
\[
 \chi_0(t)=1\ (t\le-\delta),\quad \chi_0(t)=0\ (t\ge\delta),
 \qquad \eta(t)=1\ (|t|\le2\delta),\quad \eta(t)=0\ (|t|\ge3\delta).
\]
At step $j$ use $(\xi,t)=(\xi_j,t_j)$ and diagonal matrices $C_\chi,C_\eta$ with entries $\chi_0,\eta$ evaluated at $t-\lambda\Delta_j(z_i)$. They commute with the current pairing $J$, which connects only equal positions. With $a^\dagger=a^\sh$ set
\begin{equation}\label{eq:clutch}
 a=1+C_\chi v(\upsilon(\xi)-1),\qquad
 F=\mathcal W(a)\mathcal W(a)^\dagger,\qquad
 v'=e_3+C_\eta(F-e_3)C_\eta.
\end{equation}
The new matrix $v'$ has pairing $\diag(J,-J,J)$, is self-adjoint and equals $e_3$ near infinity. Its propagation is at most $6\prop_z v$ by polynomial degree. Each copy retains its positions. The number of copies is bounded independently of $n$.

Since $\mathcal W$ has degree three, $\|F\|_{\dom}+\|v'\|_{\dom}\le e^{O(n)}$. In any row or column where $C_\eta\ne1$, the centre differs from $t$ by more than $2\delta$ and varies by at most $12j\prop_z v<\delta$ along every monomial of $F$. Thus $C_\chi$ is constant along each such product, either zero, giving $F=e_3$, or one, giving $r_a=s_a=-(v^2-v)|\upsilon-1|^2$. By \cref{lem:column}, in both regions $F-e_3$ is bounded by $\|v^2-v\|_{\dom}$ times a fixed polynomial in $1+\|v\|_{\dom}$. Row and column restrictions are contractive, so $\|F-v'\|_{\dom}\le e^{-\omega(n)}$. Since $F^2=F$, we also have $\|(v')^2-v'\|_{\dom}\le e^{-\omega(n)}$, uniformly in the parameters.

After the last step, \eqref{eq:correct} gives a homotopy of projections. At $\lambda=0$ the centres coincide, so the estimates hold without a propagation bound. We may therefore join $v_n$ to $\mathfrak p(v_n)$ by the straight segment, since their difference has norm $e^{-\omega(n)}$. For an idempotent $v$ we then have $v'=F$. With $u=1+v(\upsilon-1)$, the frames $\mathcal W(a)$ and $\mathcal W(a)u^{-1}$ extend across infinity on the upper and lower half-planes respectively. Their transition is $\upsilon$ on $\im v$ and the identity on its orthogonal complement. Subtracting the class at infinity thus multiplies the class by $\beta$ at each step.

At $\lambda=1$, if $C_{\eta,i}=0$ at any step, \eqref{eq:clutch} splits off a scalar block on the copies of $i$, and every subsequent step preserves this decomposition. Outside these blocks, a nonzero entry $(i,k)$ requires $|t_j-\Delta_j(z_\ell)|<3\delta$ for $\ell=i,k$ at every step $j$. For $t_j\ge6\delta$ the gap is greater than $3\delta$, so propagation below $\delta/m_{\rm B}$ implies \eqref{eq:match}. Scalar blocks on copies of a single index already satisfy it. The condition defines a closed unital subalgebra, hence also holds after applying \eqref{eq:correct}. Every position has a gap at least $1/m_{\rm B}=20\delta$, so the projection is scalar if all $t_j\le6\delta$. It is scalar at infinity by \eqref{eq:clutch}.
\end{proof}

\begin{proof}[Proof of \cref{thm:vanishing} from \cref{thm:transfer}]
Suppose first that $G$ is finitely generated. For a nonsingular Hermitian form $b$ over $B$ we apply \cref{lem:cut} to the matrices $w_n$ of \cref{thm:transfer}.

Let $\mathcal I_{\rm B}$ be the ideal of continuous $I$-valued matrices satisfying \eqref{eq:match} and vanishing on $\Sigma_0$. Subdivision at $t_j=6\delta$ gives a cell structure on $\Sigma$ with $\Sigma_0$ a subcomplex. On an open cell outside $\Sigma_0$ the nonempty tuples $\mathbf S_i=(S_j(z_i))_{t_j\ge6\delta}$ split the matrix into blocks according to their $G$-orbits. In one block write $\mathbf S_i=s_i\mathbf S$ and $H=\operatorname{Stab}(\mathbf S)$, finite since it preserves a nonempty finite set. The support condition $g\in s_i Hs_k^{-1}$ identifies this block by diagonal translation with a matrix algebra over $\crz{H}{A}$. On faces the constraints only increase, so restriction to each skeleton is onto by radial extension. Its kernel is a sum of suspensions of the cell algebras. Thus $\LQ(\mathcal I_{\rm B})=0$ by hypothesis and \cref{lem:Banach}.

Adjoining the scalar matrices satisfying~\eqref{eq:match} gives a split extension containing $p_{\rm B}$ and $J'$. By excision the form on $\im p_{\rm B}$ agrees rationally with its scalar image. Reduction in all factors now gives
\[
 0=\beta^{m_{\rm B}}\big([\mathfrak p(w_n),J]-[\iota\aug(\mathfrak p(w_n)),J]\big)
   =2\beta^{m_{\rm B}}\big([b]-[\iota\aug(b)]\big)
\]
by~\eqref{eq:tclass}. Thus $\pi_0\LQ(I)=0$ by~\eqref{eq:bott}. Suspensions of $A$ give all degrees by \eqref{eq:suspension} and periodicity. For general $G$ the crossed products by finitely generated subgroups have dense union, so \cref{lem:Banach} finishes the proof.
\end{proof}

\section{Operators on pairs of paths}\label{sec:operators}

Fix $G,A,B,b$ as in \cref{thm:transfer} and a word length $|g|$ with left invariant metric $d_G$ from a finite symmetric generating set. We realize $b$ as the restriction of a constant pairing $J_p=J_p^*=J_p^{-1}$ to the image of $p=p^\sh=p^2\in M_{d_p}(B)$ as in \cref{lem:Banach}. To sum products of translated coefficients we choose
\begin{equation}\label{eq:moment}
 p=\sum_g p_g[g],\qquad M=\sum_g e^{\kappa_0|g|}\|p_g\|<\infty
\end{equation}
for some $\kappa_0>0$. The exponential moment follows from the truncation argument of~\cite[Proposition~2.2]{OAIbass}. A sufficiently close symmetric finite truncation $v$ satisfies $4\|v^2-v\|<1$ also with a small exponential weight. Applying \eqref{eq:correct} along the segment from $p$ to $v$ preserves the Witt class.

\subsection{Weighted pullbacks}

A path $x\in\cP$ is a step function $[-1,0]\to G$ up to values at its finitely many cuts. A list of $d+1$ labels gives a simplex $-1\le v_1\le\cdots\le v_d\le0$ of cut times. Deleting zero length intervals and merging equal neighbours gives a unique reduced list with strictly ordered interior cuts.

\begin{definition}[Test forms]\label[definition]{def:test}
The space $\cF$ consists of real differential forms of bounded degree on the path simplices. The forms are smooth up to the faces, restrict compatibly to them and agree under pullback by the maps that merge equal neighbours. Each form depends only on the path outside some neighbourhood of $-1$. For every integer $j\ge0$ there is a constant $C_j$ such that on any simplex with $d$ cuts the coordinate derivatives of order $j$ of every coefficient are bounded by $C_j^{d+1}$, uniformly in the labels.
\end{definition}

On $\cF$ put $\eps=(-1)^{\degree}$ and let $U_g$ be pullback by $x\mapsto g^{-1}x$. The map $F_u$, $u\ge0$, appends an interval of length $u$ labelled $1$ and retains the last unit, translated back to $[-1,0]$. For $u\ge1$ it is constant. We use this contraction to compute the Witt class and deform its pullback by parallel transport to obtain small propagation.

\begin{definition}[Regularity of the connection]\label[definition]{def:regularity}
A family $(\btheta_\tau)_{0\le\tau\le1}$ of $G$-invariant real one-forms on $\cP$ is \emph{regular} if $\btheta_0=0$, each form is smooth on the closed path simplices and compatible with their face identifications and the forms and all their derivatives depend continuously on $\tau$. They depend on the path only through its restriction to a common closed subinterval of $(-1,0)$. In absolute cut coordinates the coefficients of $\btheta_\tau$ and $\ud\btheta_\tau$, including their pullbacks and contractions under $(s,x)\mapsto F_s x$, have derivatives of every fixed order bounded independently of $\tau$, the labels and the number of cuts, with the other parameters fixed.
\end{definition}

For a regular family write $\btheta=\btheta_\tau$, $\ud_\btheta=\ud+\btheta\wedge$ and $\Omega=\ud\btheta$, also viewed as an operator by exterior multiplication. With $F(s,x)=F_s x$, write
\begin{align}
 F^*\Omega&=\bar\Omega_s+\ud s\wedge\beta_s,\quad
 y_u=\int_0^u\beta_s\,\ud s,\quad
 \rho_u=\exp\int_0^u (F^*\btheta)(\partial_s)\,\ud s,\label{eq:z}\\
 \rho_u F^* f&=K_u f+\ud u\wedge H_u f,\qquad
 Y_u=-y_u\wedge H_u,\quad L_u=y_u\wedge K_u .\label{eq:KH}
\end{align}
The operators $K_u,H_u$ have degrees $0,-1$. With $\br{S}{T}=ST-(-1)^{ij}TS$ for parities $i,j$, we have
\begin{align}
 \br{\ud_\btheta}{H_u}&=\partial_u K_u+Y_u,&
 \br{\ud_\btheta}{Y_u}&=[\Omega,H_u]+\partial_u L_u,\label{eq:HK}\\
 \br{\ud_\btheta}{K_u}&=-L_u,&
 \br{\ud_\btheta}{L_u}&=-[\Omega,K_u].\label{eq:KL}
\end{align}
Indeed $\ud_x\log\rho_u=F_u^*\btheta-\btheta-y_u$ by \eqref{eq:z}. Applying $\ud_x+\ud u\wedge\partial_u+\btheta\wedge$ to \eqref{eq:KH} and comparing terms with and without $\ud u$ gives the first column. Commuting once more gives the second since $\ud_\btheta^2=\Omega$. At zero time $K_0=1$, $L_0=0$.

\subsection{The two orders of concatenation}

We use the opposite algebra on the second path. For matrices this means that $A_1\boxtimes A_2$ acts by $A_1\otimes A_2^\trp$. For real operators of parities $i,j$ the product and the adjoint for \eqref{eq:pairing} are
\begin{align}
 (A_1\boxtimes A_2)(A_3\boxtimes A_4)&=(A_1A_3)\boxtimes(A_4A_2),\label{eq:op}\\
 (A_1\boxtimes A_2)^\sh&=(-1)^{ij}(A_2\eps^i)\boxtimes(\eps^j A_1).\label{eq:sh}
\end{align}
Coefficients in $M_{d_p}(B)$ multiply in the first order with adjoint $a^\sh=J_pa^*J_p$. The total grading is $\eps_{\rm tot}=\eps\boxtimes\eps$. By \eqref{eq:convolution} and \eqref{eq:op}--\eqref{eq:sh} the operator
\begin{equation}\label{eq:P}
 P=\sum_g (U_g\boxtimes U_{g^{-1}})\otimes p_g[g]
\end{equation}
is an even self-adjoint idempotent. In its corner put
\[
 D_x=P(\ud_\btheta\boxtimes 1)P,\qquad D_y=D_x^\sh=P(\eps\boxtimes \ud_\btheta)P,\qquad
 D=D_x+D_y,\qquad O=D^2.
\]
The two differentials before compression commute with $P$ by invariance and anticommute with one another by parity. Hence
\[
 O=O_x+O_y,\qquad O_x=P(\Omega\boxtimes1)P,\qquad O_y=P(1\boxtimes\Omega)P .
\]
For $A_u$ one of $H_u,Y_u,K_u,L_u$ we put
\[
 A_x(u)=P(A_u\boxtimes 1)P,\qquad A_y(u)=A_x(u)^\sh.
\]
Before compression by $P$, each differential commutes in the graded sense with the operators on the other factor. Thus \eqref{eq:HK} and its adjoint give
\begin{align}
 \br{D}{H_\xi(u)}&=\partial_u K_\xi(u)+Y_\xi(u),\label{eq:xyH}\\
 \br{D}{Y_\xi(u)}&=[O,H_\xi(u)]+\varsigma_\xi\partial_u L_\xi(u),
 \qquad \varsigma_x=1,\quad \varsigma_y=-1. \label{eq:xyY}
\end{align}
The sign changes on taking the adjoint of the commutator with $Y_x$. Both $K_\xi(0)$ equal $P$.

The length $m$ of a word counts its factors with a time variable. The $i$th such factor is $H_{\xi_i}(u_i)$, $Y_{\xi_i}(u_i)$, $K_{\xi_i}(u_i)$ or $L_{\xi_i}(u_i)$, with $\xi_i\in\{x,y\}$ and $u_i\ge0$. Expanding the $m+1$ copies of $P$ between and at the ends of these factors gives increments $g_0,\ldots,g_m$. With $\alpha$ fixing scalars, put
\begin{align}
 b_i&=g_0\cdots g_{i-1},\qquad h=g_0\cdots g_m,\qquad \Lambda=\sum_{i=0}^m|g_i|,\label{eq:prefix}\\
 a_{\mathbf g}&=p_{g_0}\alpha_{b_1}(p_{g_1})\cdots\alpha_{b_m}(p_{g_m})[h],
 \qquad \sum_{\mathbf g}e^{\kappa_0\Lambda}\|a_{\mathbf g}\|\le M^{m+1}.\label{eq:coeff}
\end{align}
Moving translations past the interval maps on the first path appends labels $b_i$ to $x$ in increasing order of the assigned indices. On the second the increments are $g_m^{-1},\ldots,g_0^{-1}$. The prefix for interval $i$ is $h^{-1}b_i$, so in common coordinates this path starts at $hy$ and appends $b_i$ in decreasing order (\cref{fig:path-orders}). Invariance makes the transport factors multiply in these same orders.

\begin{figure}[htbp]
  \centering
  \includegraphics[width=.78\linewidth]{figures/path-orders.pdf}
  \caption{In this example the odd-numbered intervals are assigned to $x$ and the even-numbered intervals to $y$. Time runs from left to right on both paths. The brackets mark the final unit intervals $x'$ and $y'$.}
  \label{fig:path-orders}
\end{figure}

Write $T_x,T_y$ for the two total lengths and $x',y'$ for the last unit intervals in common coordinates. The pullbacks evaluate the two test forms at $h^{-1}x'$ and $y'$ respectively. Thus an entry at $h$ has row $(x,y')$ and column $(h^{-1}x',y)$, so \eqref{eq:prop} compares $x$ with $x'$ and $hy$ with $y'$. Let $V(x)$ be the sum of the jump lengths and the distance of the final label to $1$. The concatenations have variations at most $V(x)+\Lambda,V(y)+\Lambda$ since the prefixes run from $1$ to $h$ and back and omitting prefixes only shortens the lists. When $T_x,T_y>1$ the paths $h^{-1}x',y'$ are independent of the initial paths, have at most $m$ jumps each and satisfy
\begin{equation}\label{eq:endV}
 V(h^{-1}x')\le\Lambda,\qquad V(y')\le\Lambda.
\end{equation}

\subsection{Integration and composition}

\begin{definition}\label[definition]{def:words}
A word may also contain $D_\xi,O_\xi$ and parity operators, the latter movable to the ends with signs. We allow the identity and parity operators outside the corner. We integrate against $\phi(\mathbf u)\,\ud\mathbf u$ on $[0,\infty)^m$, with $\phi$ smooth up to the faces. A series of such words is \emph{admissible} if the following bounds hold with constants $T_*,c,C_j$ independent of the connection parameters.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item All multipliers are supported on $T=T_x+T_y\le T_*$. At length $m$ the number of words and the sup norms of all derivatives of order $j\ge0$ of their multipliers are at most $C_j^{m+1}$.
\item There are at most $c$ occurrences of $K,L,D$ in each word. With weights $0,1,0,1,1,2$ for $H,Y,K,L,D,O$ respectively, its weight is at most $m+c$.
\end{enumerate}
For a family on a compact interval the bounds are uniform and the multipliers with all derivatives depend continuously on the parameter.
\end{definition}

Concatenation preserves the bounds. Before combining adjacent copies of $P$ by $P^2=P$, the bound in \eqref{eq:coeff} has at most one extra factor $M$. The same applies when deleting $K_\xi(0)$. On $f_1,f_2\in\cF$ we test $(A_1\boxtimes A_2)\otimes a'$ by
\begin{equation}\label{eq:tests}
 (A_1f_1)(x)\otimes (A_2f_2)(y)\otimes a'.
\end{equation}

Both convergence and the curvature estimate will use the same bound. For alternating bilinear forms $B_i$ of Hilbert--Schmidt norm at most one on a real Hilbert space and $k=2d\ge2$ vectors,
\begin{equation}\label{eq:exterior}
 |(B_1\wedge\cdots\wedge B_d)(\Xi_1,\ldots,\Xi_k)|
 \le (\sqrt{k}/2)^{k/2}\prod_{i=1}^k\|\Xi_i\|.
\end{equation}
On an orthonormal basis of the span, $|B^{\wedge d}|=d!|\operatorname{Pf}(B)|\le d! k^{-k/4}$ for $\|B\|_{\rm HS}\le1$ by the arithmetic--geometric mean inequality on squared singular values. Signed polarization introduces a factor $d^d/d!$, and Hadamard's inequality bounds the change of basis.

\begin{lemma}\label[lemma]{lem:calculus}
Modulo equality on all pairs of test forms in \eqref{eq:tests}, the admissible series of \cref{def:words} form a real algebra $\mathcal R$ with involution \eqref{eq:sh}. They have representatives in normal form, with all occurrences of $D_x$ on the left and of $D_y$ on the right of each word. For $\xi=x,y$ the expressions admitting representatives supported on $T_\xi\ge2$ form two-sided ideals $\cI_\xi$ which the involution interchanges. Write
\[
 \cI=\cI_x+\cI_y,\qquad \cJ=\cI_x\cI_y+\cI_y\cI_x .
\]
Every element of $\cJ$ admits a representative in normal form supported on $T_x,T_y\ge2$.
\end{lemma}
\begin{proof}
Moving $D_x$ left and $D_y$ right makes both act on outputs by \eqref{eq:op}. Before compression a differential commutes with $P$ and its curvature and graded commutes with the other side. By \eqref{eq:HK}--\eqref{eq:KL} and their adjoints each interchange moves the differential or removes it, creating at most one ordinary time derivative. Only one factor uses that time, so the derivative may act on the entire word before multiplication by $\phi$. As there are at most $c$ differentials, this gives polynomially many terms in $1+m$ with boundedly many derivatives.

On each path, in its own order, use the initial cuts $v_i$ and absolute times $t_i=u_1+\cdots+u_i$, with $t_0=0$. The Jacobian is one. Pulling back the test form successively in both cuts and times gives its value on the last unit interval, with factors
\[
 \rho,\qquad \int_{t_{i-1}}^{t_i}\beta_s\,\ud s,\qquad
 \Omega_i=\bar\Omega_{t_i}+\ud t_i\wedge\beta_{t_i}.
\]
The integral transforms by pullback because the time shift contributes $\Omega(V,V)=0$ for the velocity $V$ of the moving path. By \eqref{eq:KH} we extract $\ud u_i$ at $H,Y$ in path order, with the extra signed one-form at $Y$, and set $\ud u_i=0$ at $K,L$ while still integrating. Thus at least $m-c$ differentials are extracted. The weight bound leaves bounded output degree for fixed inputs.

Choose $a\in(-1,0)$ so that the test forms depend only on the restriction to $[a,0]$. We may replace each translated cut $v-T_\xi$ by its image under a smooth nondecreasing function equal to $-1$ on $(-\infty,-1]$ and to the identity on $[a,0]$. This leaves the pullback unchanged when a cut, including the point of concatenation, passes through $-1$. The interior support of the connection gives smoothness up to faces, compatibility there and independence near $-1$.

Let $d$ count initial cuts on both paths. On $k$ coordinates each two-form has Hilbert--Schmidt norm $O(k)$ by regularity. Thus \eqref{eq:exterior} bounds the wedge coefficients by $C^k k^{3k/4}$, while Hadamard's inequality gives $C^k k^{k/2}$ for one-forms. There are at most exponentially many ways to distribute $m+O(1)$ coordinates among these types of forms. For fixed connection parameters \eqref{eq:z} bounds transport and each fixed order of derivatives exponentially in $1+d+m$. For forms of bounded degree, differentiating the factors and substituting the cut coordinates introduce at most a polynomial times an exponential in $1+d+m$. By \eqref{eq:coeff} and the time simplex volume we obtain the summable majorant
\begin{equation}\label{eq:fixedn}
 C^{d+m+1}(1+d+m)^{c'}(1+m)^{3m/4}\frac{T_*^m}{m!}
\end{equation}
for each derivative order, also after any fixed number of concatenations. It gives the exponential bounds of \cref{def:test}.

Left multiplication by a fixed integrand $A_3\boxtimes A_4$ replaces $f_2$ by $A_4f_2$ and applies $A_3$ to the first output, with left multiplication of coefficients. Fixed integrands preserve the test space, and \eqref{eq:fixedn} justifies all interchanges. Right multiplication reverses the roles. Splitting by parity, the adjoint exchanges tests and outputs with fixed signs. Thus the operations respect equality on tests.

For normal form we integrate by parts at each interchange. The derivative falls on $\phi$ or gives $K_\xi(0)=P$ or $L_\xi(0)=0$ at a face. This preserves both total times and adds at most one $K,L$ or removes one interval per differential, preserving admissibility. The times add under multiplication and interchange under $\sh$, proving the ideal assertions.
\end{proof}

\section{A path of orthogonal projections}\label{sec:algebra}

A cutoff in $T_x+T_y$ leaves errors in the sum $\cI$ of the ideals in \cref{lem:calculus}. To use finite partitions in both variables we need representatives supported on $T_x,T_y\ge2$. We therefore construct a projection whose difference from a scalar projection lies in $\cJ$.

Work in a real unital algebra with involution $\sh$ exchanging the two ideals $\cI_x,\cI_y$. Write $e,o$ for the even and odd projections of a self-adjoint grading $\eps_{\rm tot}$, and assume $\eps_x^2=1$, $\eps_x^\sh\eps_x=\eps_{\rm tot}$.

\begin{proposition}\label[proposition]{prop:projection}
Let $P$ be an even self-adjoint idempotent and $Q=PQP$ an odd self-adjoint element such that $P-Q^2\in\cI$. There is an orthogonal projection $E$ for the constant form
\begin{equation}\label{eq:four}
 J_4=\begin{pmatrix}0&1\\1&0\end{pmatrix}\oplus1\oplus(-1)
 \qquad\text{with}\qquad E-E_0\in M_4(\cJ),\quad E_0=\diag(0,0,0,1).
\end{equation}
The construction is polynomial in the given elements and in a chosen decomposition $P-Q^2=Z_x+Z_y$ with $Z_\xi\in\cI_\xi$.

If $R=P-Q^2\in\cJ$ satisfies $QR=0$, $eR=R$ and $\eps_xR=R\eps_x=R$, there is a polynomial path of $J_4$-orthogonal projections satisfying \eqref{eq:four} throughout, from $E$ to
\begin{equation}\label{eq:endpoint}
 E_{\rm flat}=\tfrac12\begin{pmatrix}R&R\\R&R\end{pmatrix}
              \oplus0\oplus(1-R).
\end{equation}
\end{proposition}
\begin{proof}
Modulo $\cI$, $Q$ interchanges the two graded parts of $P$ isometrically. The elementary factorization~\cite[Chapter~III, Example~5.10.1]{Weibel} lifts this interchange up to sign to an invertible map. We need its error in the original algebra. Put
\[
 \mathsf B=\eps_{\rm tot}(2P-1),\qquad
 \mathsf S=(1+eQ)(1-oQ)(1+eQ),\qquad
 \mathsf C=\mathsf S^\sh(-\eps_{\rm tot})\mathsf S .
\]
Since $(eQ)^2=(oQ)^2=0$, all inverses are polynomial. With $Z=P-Q^2$, expansion gives $\mathsf S=\mathsf S_0+\mathsf S_1$ for $\mathsf S_0=1-P+\eps_{\rm tot}Q$, $\mathsf S_1=(1+eQ)Z$, and
\[
 \mathsf B-\mathsf C=\eps_{\rm tot}Z+\mathsf S_1^\sh\eps_{\rm tot}\mathsf S
                      +\mathsf S_0^\sh\eps_{\rm tot}\mathsf S_1 .
\]
Expanding $Z$ in the displayed terms and in $\mathsf S_1$ while keeping $\mathsf S$ fixed gives $A_x+A_y$ with $A_\xi\in\cI_\xi$, grouping $Z_x,Z_y^\sh$ together. Thus $X=(A_x+A_y^\sh)/2$ belongs to $\cI_x$ and $\mathsf B-\mathsf C=X+X^\sh$.

Consider $a=\eps_x\mathsf S(1+\mathsf C^{-1}X)$ from the form $\mathsf B$ to $-1$. We have
\[
 a^\sh(-1)a=\mathsf B+X^\sh\mathsf C^{-1}X\equiv\mathsf B\pmod{\cJ}.
\]
In the quotient the factors $1+\mathsf C^{-1}X$ and $1+\mathsf C^{-1}X^\sh$ multiply in either order to $\mathsf C^{-1}\mathsf B$. Thus $a$ is invertible there and its inverse is $a^\dagger=-\mathsf B a^\sh$. By \cref{lem:column} the range projection of $\mathcal W(a)$ satisfies \eqref{eq:four} after embedding the first coordinate isometrically by $(1,\mathsf B)^\trp/\sqrt2$ into the hyperbolic plane.

In the last assertion $QR=0$ gives $R^2=R$. Then $\mathsf S$ equals $\eps_{\rm tot}Q$ on $P-R$ and the identity on $R,1-P$, so $\mathsf B-\mathsf C=2R$. Along the segment from $X$ to $R$ the decomposition into adjoints persists. At $R$, $a=\eps_x\mathsf S(1-R)$ and $r_a=s_a=R$, giving \eqref{eq:endpoint}.
\end{proof}

\subsection{A differential and a contraction modulo \texorpdfstring{$\cI$}{I}}

We construct $Q$ by killing the curvature and contracting the resulting differential modulo $\cI$. For odd self-adjoint $D,H$ put $O=D^2$ and $Y=1+DH+HD$. Graded commutation with $D$ is modelled on the free algebra in $H,Y,O$ by
\begin{equation}\label{eq:derivation}
 \partial H=Y-1,\qquad \partial Y=OH-HO,\qquad \partial O=0 .
\end{equation}
Here $\partial^2=[O,-]$. The involution fixes the letters, whose lengths are $1,1,0$ and weights $0,1,2$, respectively.

\begin{lemma}\label[lemma]{lem:correction}
There are odd self-adjoint series $W,k$ of positive length satisfying
\begin{equation}\label{eq:formal}
 O+\partial W+W^2=0,\qquad \partial k+Wk+kW=1 .
\end{equation}
At length $m$ the weights in $W,k$ are at most $m+1,m-1$, respectively, and the sums of absolute coefficients are at most $C^m$ for an absolute constant $C$. At $Y=O=0$ we have $W=0$ and $k=-H$.
\end{lemma}
\begin{proof}
Starting with $W'=0$ we form
\[
 F=O+\partial W'+(W')^2,\qquad \Upsilon=Y+W'H+HW',\qquad
 \Delta=\tfrac12(HF+FH).
\]
The derivation $\partial+[W',-]_{\rm gr}$ kills $F$ and sends $H$ to $\Upsilon-1$. Replacing $W'$ by $W'+\Delta$ therefore replaces $F$ by
\[
 \tfrac12(\Upsilon F+F\Upsilon)+\Delta^2 .
\]
Its minimum length increases, and induction gives weight at most $m+2$ at length $m$. Thus the self-adjoint increments converge coefficientwise to give the required $W$ since $\partial$ decreases length by at most one.

For $t>0$ let $w_j,f_j$ be the sums of absolute coefficients weighted by $t^{\rm length}$ in $W'$ and $F$ after $j$ steps. Then
\[
 w_{j+1}\le w_j+t f_j,\qquad
 f_{j+1}\le t(1+2w_j)f_j+t^2 f_j^2.
\]
For $t=1/16$ and $f_0=1$ these inequalities give $w_j\le1$ and $f_{j+1}\le f_j/2$. At the limit $\Upsilon=Y+WH+HW$ has weighted sum at most $3t$. The derivation $\nabla=\partial+[W,-]_{\rm gr}$ satisfies $\nabla^2=0$ and $\nabla H=\Upsilon-1$, so $\nabla \Upsilon=0$. Consequently
\[
 k=-\tfrac12\big(H(1-\Upsilon)^{-1}+(1-\Upsilon)^{-1}H\big)
\]
satisfies $\nabla k=1$. The geometric series converges in this norm and $\Upsilon$ has weight at most its length. This gives both bounds. When $O=0$ the initial error vanishes, and if also $Y=0$ then $k=-H$.
\end{proof}

Fix a smooth $\chi\colon[0,\infty)\to[0,1]$ equal to one on $[0,6]$ and zero on $[7,\infty)$. We evaluate series by substituting
\begin{equation}\label{eq:subs}
 H(u)=\tfrac12(H_x(u)+H_y(u)),\qquad
 Y(u)=\tfrac12(Y_x(u)+Y_y(u)),\qquad O=D^2
\end{equation}
and integrating each word against $\chi(T)$. The empty word gives $P$. Denote this operation by $\mathcal A_\chi$. The bounds in \cref{lem:correction} give admissible series, also for products and derivatives in \eqref{eq:formal}.

With $\mathcal D=D+\mathcal A_\chi(W)$ and $\mathsf h_*=\mathcal A_\chi(k)$ we obtain
\begin{equation}\label{eq:defect}
 \mathcal D^2,\quad \mathcal D\mathsf h_*+\mathsf h_*\mathcal D-P\ \in\ \cI .
\end{equation}
Indeed the product error has multiplier $\chi(T_1)\chi(T_2)-\chi(T_1+T_2)$. For graded commutation with $D$, integration by parts in \eqref{eq:xyH}--\eqref{eq:xyY} gives $-P$ and zero on the respective zero faces, hence \eqref{eq:derivation} up to terms with $\chi'(T)$ and one $K$ or $L$. Both errors are supported on $T\ge6$. Splitting by $\eta(T_x)$ and $1-\eta(T_x)$, with $\eta$ smooth, zero up to $2$ and one from $4$ onwards, puts them in $\cI_x$ and $\cI_y$ with admissible representatives. Now \eqref{eq:formal} gives \eqref{eq:defect}.

\subsection{The flat connection}

We choose the contraction so that at $\tau=0$ its error factors through constant paths. Put
\[
 \mathsf h_\xi=-\int_0^\infty\chi(u)H_\xi(u)\,\ud u,\qquad
 R_\xi=-\int_0^\infty\chi'(u)K_\xi(u)\,\ud u\quad(\xi=x,y),\qquad R=R_yR_x .
\]
We have $\mathsf h_y=\mathsf h_x^\sh$, $R_y=R_x^\sh$ and $R_\xi\in\cI_\xi$. Define
\begin{equation}\label{eq:Q}
 \mathsf h=(P-R)\big(\mathsf h_*+\tfrac12(R_y\mathsf h_x+\mathsf h_yR_x)\big)(P-R),\qquad
 Q=\mathcal D+\mathsf h\mathcal D \mathsf h .
\end{equation}
Since $R_\xi\in\cI_\xi$, $\mathsf h\equiv\mathsf h_*\pmod{\cI}$. Both $\mathsf h,Q$ are odd and self-adjoint. In the $P$-corner modulo $\cI$, \eqref{eq:defect} gives a contracting homotopy $\mathsf h$ for $\mathcal D$. By Manetti and Spagnoli~\cite[Lemma~3.3]{MS}, with the sign convention $\mathcal D\mathsf h+\mathsf h\mathcal D=P$, the map $\mathsf h\mathcal D\mathsf h$ is a contracting homotopy of square zero. Hence $Q^2\equiv P$. Thus \cref{prop:projection} applies with $\eps_x=\eps\boxtimes1$.

At $\tau=0$ we have $O=Y=0$, whence $\mathcal D=D$ and $\mathsf h_*=(\mathsf h_x+\mathsf h_y)/2$ by \cref{lem:correction}. Integrating \eqref{eq:xyH} gives
\begin{equation}\label{eq:contraction}
 D\mathsf h_\xi+\mathsf h_\xi D=P-R_\xi,\qquad DR_\xi=R_\xi D .
\end{equation}
The second equality uses $D^2=0$. Let $\iota_0$ include constant zero-forms and $\ev_\ell$ evaluate the degree-zero component at the constant path $\underline\ell$. On the support of $\chi'$ the uncompressed $K_u$ equals $\iota_0\ev_1$. Expanding $P$ on both sides of it gives
\begin{equation}\label{eq:Rx}
 R_x=\sum_{g,g'}(\iota_0\ev_{(g')^{-1}}\boxtimes U_{(gg')^{-1}})\otimes (p_g[g])(p_{g'}[g']).
\end{equation}
Grouping by $\ell=(g')^{-1}$ gives $c_\ell=p(p_{\ell^{-1}}[\ell^{-1}])$ with $\sum c_\ell=p$ and $pc_\ell=c_\ell$. Translations preserve $\iota_0$, so by \eqref{eq:op}
\begin{equation}\label{eq:Rxy}
 R=R_yR_x=\sum_{\ell,\ell'}(\iota_0\ev_\ell\boxtimes \iota_0\ev_{\ell'})\otimes c_{\ell'}^\sh c_\ell .
\end{equation}
Thus $R\in\cJ$, $R^\sh=R^2=R$ by $\ev_\ell\iota_0=1$ and the two middle sums, and $DR=RD=0$ by $\ud\iota_0=\ev_\ell\ud=0$.

The middle factor of $\mathsf h$ in \eqref{eq:Q} is now the average of $\mathsf h_y+R_y\mathsf h_x$ and its adjoint. Their anticommutators with $D$ equal $P-R_y+R_y(P-R_x)=P-R$ by \eqref{eq:contraction}. Thus $D\mathsf h+\mathsf h D=P-R$ with $\mathsf h R=R\mathsf h=0$. The same argument in the $P-R$ corner gives $Q^2=P-R$ and $QR=0$. The bidegree $(0,0)$ of $R$ gives the remaining hypotheses of \cref{prop:projection}.

First vary $X$ from $R$ to the value from the splitting in \eqref{eq:defect} and \eqref{eq:Q}, then vary $\tau$ from zero to one. Along this path from $E_{\rm flat}$ the difference $E-E_0$ has continuous admissible representatives supported on $T_x,T_y\ge2$ by polynomiality and \cref{lem:calculus}.

\section{Finite matrices and the proof of the transfer theorem}\label{sec:finite}

A single finite partition will approximate the entire path of projections. At $E_{\rm flat}$ the factorization \eqref{eq:Rxy} determines the Witt class. At $\tau=1$ we discard coefficients of large propagation. Since the second kernel acts by transpose, we estimate the two row suprema separately at fixed increments and lengths before integrating.

\subsection{Kernel estimates}

Let $\mathcal X_\infty$ consist of pairs $(x,I)$ of a reduced path and an increasing monomial $\ud v_I$ in its cut differentials, graded by $|I|$ modulo two. It is a countable disjoint union of open simplices with their Borel structures. For a scalar kernel $A'$ on $\mathcal X_\infty$, let $\|A'\|_{\row}$ be the supremum of the total variations of its rows.

In normal form with $T_x,T_y\ge2$ the differentials act only on coefficients. For fixed increments and lengths, each row is supported on the monomials of a single path given by the last unit interval. For almost all lengths its cuts after merging have the form $t_i-T_\xi$ with differentials $\ud t_i-\ud T_\xi$. To weight variation and degree take $\kappa=\kappa_0/12$ and $\zeta>0$ and put
\begin{equation}\label{eq:Z}
 \varpi(x,I)=e^{\kappa V(x)}(\zeta n)^{|I|},\qquad
 \widetilde A_i=\varpi^{-1} A_i \varpi.
\end{equation}
The change of basis $\varpi\otimes \varpi^{-1}$ preserves \eqref{eq:pairing} and is made after all differentiations. We estimate the sum over words and increments of
\begin{equation}\label{eq:abssum}
 \int_{\mathbf u\ge0}|\phi(\mathbf u)|\,
       \|\widetilde A_1\|_{\row}\|\widetilde A_2\|_{\row}
       \|a_{\mathbf g}\|\,\ud\mathbf u .
\end{equation}
The suprema are measurable by continuity in the initial cuts and countable dense subsets of the simplices. Throughout we take $\nu=1/8$, $q_{\rm c}=0.58$, $q_0=0.70$ and $\delta_q=0.01$.

\begin{proposition}[Kernel estimates]\label[proposition]{prop:estimates}
Fix a finite collection of admissible families in normal form supported on $T_x,T_y\ge2$, possibly including finitely many products, with connection still to be chosen. There exist $\zeta,\gamma,c>0$ and $N\in\mathbb N$ such that for every sufficiently large $n$ there are a regular family $\btheta_\tau$, a $G$-invariant function $q\colon\cP\to[0,1]$ and an equivariant map $\pi\colon\cP\to\ell^2(G)$ with the following properties. Both maps are continuous on each closed simplex, and $\pi(x)$ is a probability supported on at most $N$ points when $q(x)>q_0$.
\begin{enumerate}[label=(\roman*),leftmargin=2em]
\item The sum \eqref{eq:abssum} converges uniformly in the parameters for fixed $n$ and is at most $e^{\gamma n}$. The terms with $m>n^2$ or $\Lambda>n^2$ contribute at most $e^{-cn^2}$.
\item At $\tau=1$ the sum is at most $e^{-100\gamma n}$ if on either factor we restrict to rows for which the pair $(x_{\rm in},x_{\rm out})$, respectively $(x,x')$ or $(hy,y')$, satisfies
\begin{equation}\label{eq:bad}
 \min(q(x_{\rm in}),q(x_{\rm out}))\le q_0+2\delta_q
 \quad\text{or}\quad
 \|\pi(x_{\rm in})-\pi(x_{\rm out})\|_2>\tfrac12 n^{-\nu/4}.
\end{equation}
\end{enumerate}
\end{proposition}

\Cref{sec:connection,sec:estimates} prove this proposition. We apply it simultaneously to the blocks of $E-E_0$, the products in $(E-E_0)^2$ and $R$ at the flat endpoint.

\subsection{Sampling the two kernels}

For fixed initial rows, the two indices at which the test forms are evaluated define a map of the lengths into $\mathcal X_\infty^2$. Pushing forward the length densities with coefficients \eqref{eq:coeff} gives an $M_{d_p}(B)$-valued measure representing \eqref{eq:tests}. The maps on cut coordinates are piecewise affine, hence measurable. The measure has finite variation both before and after \eqref{eq:Z}, by \eqref{eq:abssum} and $\varpi\ge1$. For products the intermediate weights cancel in the two orders of \eqref{eq:op}, and the product of the bounds \eqref{eq:abssum} gives absolute convergence.

\begin{lemma}[Uniqueness of the kernel measures]\label[lemma]{lem:separation}
For fixed initial rows, equality on all pairs of test forms in \eqref{eq:tests} implies equality of the corresponding measures on $\mathcal X_\infty^2$, both before and after \eqref{eq:Z}. This holds also for products and for the point masses representing the identity and parity operators.
\end{lemma}
\begin{proof}
For each interval with rational endpoints in $(-1,0)$ choose a smooth function $\xi$ supported on its closure and positive in its interior. The functions
\[
 f_{g,\xi}(x)=\int_{-1}^0\xi(v)\one_{\{x(v)=g\}}\,\ud v,\qquad g\in G,
\]
separate reduced paths. They generate the Borel structure of $\cP$, since the coordinate map embeds each compact set in a countable exhaustion of each reduced simplex. Polynomials in these functions and their differentials are test forms.

Fix a wedge of the $\ud f_{g,\xi}$ on each factor. Pairing the monomial indices with the coefficients of these wedges, which are bounded uniformly over the simplices, gives a measure on $\cP^2$. Applying any continuous linear functional on $M_{d_p}(B)$ gives a scalar measure. The tests determine its integrals against all coordinate polynomials, hence the measure itself by Stone--Weierstrass on the product of the compact coordinate intervals.

Near a point of a reduced simplex, choose $\xi$ with $\xi(v_i)>0$ whose support contains no other cut. For either label $g$ adjacent to $v_i$ we have $\ud f_{g,\xi}=\pm\xi(v_i)\,\ud v_i$ there. Countably many such choices recover each pair of monomials. Continuous linear functionals separate the coefficients, so the original measures agree. Multiplying by the weights in \eqref{eq:Z} preserves equality.
\end{proof}

We retain all monomials on paths with
\begin{equation}\label{eq:retain}
 \#\{\text{jumps of }x\}\le n^2,\qquad V(x)\le n^2 .
\end{equation}
Only finitely many reduced lists remain, since all labels lie in the ball of radius $n^2$. By \eqref{eq:endV} both paths at which we evaluate the forms are retained whenever $m,\Lambda\le n^2$. On each retained simplex choose a finite Borel partition and a point in each nonempty cell, common to all monomials. Constant paths give singleton cells. Let $\mathcal X_n$ be the graded set of chosen points with their monomials. For a scalar kernel $A'$, the matrix $S_n(A')$ evaluates each row at the chosen point and takes its mass on each column cell with the specified monomial. We sum and integrate
\begin{equation}\label{eq:sample}
 \sigma_n((A_1\boxtimes A_2)\otimes a')
   =S_n(\widetilde A_1)\otimes S_n(\widetilde A_2)^\trp\otimes a' .
\end{equation}
By \cref{lem:separation}, $\sigma_n$ is independent of the admissible representative. The matrix norm in \eqref{eq:pinorm} is bounded by \eqref{eq:abssum}. Since cells have fixed parity and the weights preserve the pairing, \eqref{eq:sh} gives $\sigma_n(A^\sh)=\sigma_n(A)^\sh$.

\begin{lemma}[Sampling]\label[lemma]{lem:sampling}
For all sufficiently large $n$ there are partitions such that $\sigma_n(E)$ is continuous along the path from \eqref{eq:endpoint} to $\tau=1$ and
\begin{equation}\label{eq:sampledefect}
 \|\sigma_n(E)^2-\sigma_n(E)\|_{\dom}\le e^{-c n^2}
\end{equation}
for a constant $c>0$. Within each cell we may require in addition
\begin{equation}\label{eq:oscill}
 \operatorname{osc} q<\delta_q,\qquad
 \operatorname{osc}_{\ell^2}\pi<\tfrac14 n^{-\nu/4}.
\end{equation}
\end{lemma}
\begin{proof}
The identity $E^2=E$ holds on test forms. By \cref{lem:separation} the two representatives give the same measures, so $\sigma_n(E^2)=\sigma_n(E)$. It remains to compare $\sigma_n(E^2)$ with $\sigma_n(E)^2$.

Multiplication by $E_0$ is exact. In a product of $A_1\boxtimes A_2$ and $A'_1\boxtimes A'_2$ with weights as in \eqref{eq:Z}, the terms with $m>n^2$ or $\Lambda>n^2$ in either factor contribute at most $e^{-c'n^2}$ for some $c'>0$ by \cref{prop:estimates}(i). All other intermediate indices are retained by \eqref{eq:endV}. For $(U,V)=(A_1,A'_1),(A'_2,A_2)$,
\[
 \|S_n(UV)-S_n(U)S_n(V)\|_{\row}\le\|U\|_{\row}\operatorname{osc}_n(V),
\]
where $\operatorname{osc}_n(V)$ is the supremum of the total variation norm of the difference of two rows of $V$ in the same cell. Indeed, only the intermediate row of $V$ is replaced. Subtracting tensor products one factor at a time gives the corresponding bound in \eqref{eq:pinorm}.

For fixed $n$ the remaining words and increments form a finite set. For almost all lengths the paths $h^{-1}x',y'$ are independent of the initial cuts. On each list the initial weights are constant and the row coefficients extend continuously to the closed simplex jointly with the deformation parameter. Hence the oscillations tend to zero uniformly in this parameter. By bounded convergence the integrated error can be made less than $e^{-n^2}$. Together with the tail bound this proves \eqref{eq:sampledefect}. Uniform convergence gives continuity, and refinement gives~\eqref{eq:oscill}.
\end{proof}

\subsection{The two endpoints}

The coefficient pairing in \eqref{eq:pairing} is now
\[
 J_c=\begin{pmatrix}0&J_p\\J_p&0\end{pmatrix}\oplus J_p\oplus(-J_p),
 \qquad d_c=4d_p ,
\]
by \eqref{eq:four}. We write $J_{\rm pair}$ for the pairing on one copy with coefficient $J_p$.

\begin{proposition}[Witt class at the flat connection]\label[proposition]{prop:class}
For all sufficiently large $n$ and every projection $E$ on the path constructed in \cref{sec:algebra},
\begin{equation}\label{eq:classend}
 [\mathfrak p(\sigma_n(E)),J]-[E_0,J]=2[b]\qquad\text{in }L_0(B).
\end{equation}
\end{proposition}
\begin{proof}
By \cref{lem:sampling} the projections $\mathfrak p(\sigma_n(E))$ form a continuous path, so it suffices to compute at $E_{\rm flat}$. Define $i_n$ from $B^{d_p}$ to the module with pairing $J_{\rm pair}$ by
\begin{equation}\label{eq:in}
 (i_n)_{(x,I),(\widehat y,I')}=
 \begin{cases}
  \varpi(x,\varnothing)^{-1}\varpi(\underline\ell,\varnothing)c_\ell^\sh,
       &I=I'=\varnothing,\ \widehat y=\underline\ell,\\
  0,&\text{otherwise}.
 \end{cases}
\end{equation}
With $i_n^\sh=J_pi_n^*J_{\rm pair}$, \eqref{eq:Rxy} gives
\[
 i_np=i_n,\qquad
 A_n:=\sigma_n(R)=i_n i_n^\sh,\qquad
 i_n^\sh i_n
  =\left(\sum_{|\ell|\le n^2}c_\ell\right)
       \left(\sum_{|\ell|\le n^2}c_\ell\right)^\sh .
\]
Here $J_{\rm pair}$ exchanges the indices. Constant paths have singleton cells, and their weights cancel in the last identity. By \eqref{eq:moment}, $g_n=i_n^\sh i_n=p+O(e^{-cn^2})$ is invertible in the $p$-corner for large $n$.

The fourth block of $\sigma_n(E_{\rm flat})$ is $1-A_n$ by \eqref{eq:endpoint}. Thus \eqref{eq:sampledefect} gives $\|A_n^2-A_n\|_{\dom}\le e^{-cn^2}$. On $i_n(\im p)$ the map $A_n$ acts via $g_n$, and on the complementary summand $\ker i_n^\sh$ it vanishes. Since $g_n$ is close to $p$, the series \eqref{eq:correct} gives
\[
 \mathfrak p(A_n)=i_ng_n^{-1}i_n^\sh,\qquad
 \mathfrak p(1-A_n)=1-\mathfrak p(A_n).
\]
The isometry $i_ng_n^{-1/2}$ identifies $(\im p,b)$ with $\im\mathfrak p(A_n)$. In the first two blocks, $v\mapsto(v,v)/\sqrt2$ identifies this submodule isometrically with the diagonal image for the hyperbolic pairing, contributing $[b]$. The fourth block removes $[-b]$ from $E_0$, giving a further $[b]$.
\end{proof}

\begin{proof}[Proof of \cref{thm:transfer}]
At $\tau=1$ put $v_n=E_0+\sigma_n(E-E_0)$ and suppress monomial indices. To obtain $u_n$ we keep $E_0$ and retain the $h$-coefficient of the second term at $(x,\widehat y;\widehat x,y)$ precisely when for every $(a,b')\in\{(x,h\widehat x),(hy,\widehat y)\}$ we have
\begin{equation}\label{eq:keep}
 \min(q(a),q(b'))>q_0,\qquad \|\pi(a)-\pi(b')\|_2\le n^{-\nu/4}.
\end{equation}
The adjoint exchanges the pairs up to translation by $h^{-1}$, so $u_n=u_n^\sh$. For fixed increments neither restriction increases the absolute row sums of its factor. By \eqref{eq:oscill} every discarded term satisfies \eqref{eq:bad} on at least one path before sampling. Thus \cref{prop:estimates,lem:sampling} give
\[
 \|v_n\|_{\dom}\le e^{\gamma n}+O(1),\qquad
 \|u_n-v_n\|_{\dom}\le e^{-99\gamma n},\qquad
 \|u_n^2-u_n\|_{\dom}\le e^{-90\gamma n}.
\]
The last bound holds along $[v_n,u_n]$, so $\mathfrak p(v_n)$ and $\mathfrak p(u_n)$ are homotopic.

Take $\mu_x=\pi(x)$ if $q(x)>q_0$ and otherwise the point mass at $1$, for every monomial at $x$. We may take $m_0=N$. Cauchy--Schwarz on the two supports in each comparison of \eqref{eq:keep} gives $\prop_z u_n\le\sqrt{2N}\,n^{-\nu/4}$, since $E_0$ has propagation zero.

Let $w_n$ be the truncation of \eqref{eq:correct} at $v=u_n$ through degree $k_n=\lceil\log n\rceil$ in the defect. It is self-adjoint with $\prop_z w_n\le(2k_n+1)\prop_z u_n\to0$. The tail is bounded by $e^{O(n)}(4e^{-90\gamma n})^{k_n+1}=e^{-\omega(n)}$. Hence the segment to $\mathfrak p(u_n)$ satisfies the norm and defect bounds of \eqref{eq:tcontrol}. Applying $\mathfrak p$ along this segment gives \eqref{eq:tclass} by \eqref{eq:classend} of \cref{prop:class}.
\end{proof}

\section{Construction of the connection}\label{sec:connection}

Successive averages of the path labels as in~\cite{OAIbass} will bound the contribution of the rows in \eqref{eq:bad}. The earlier scales control the transport when $q$ is small at either endpoint. At the last scale a variance controls the displacement of $\pi$. For the curvature estimate we need smooth approximations to ball masses with derivative bounds independent of the number of points in a ball.

\subsection{Approximating the masses of balls}

For $r\ge1$ let $\mathsf M$ be the symmetric matrix with entries
\[
 \mathsf M_{xy}=\min\{1,(2-d_G(x,y)/r)_+\},\qquad x,y\in G.
\]
For a finitely supported probability $\mu$ we use the maximum and the mean of the smoothed ball masses $(\mathsf M\mu)_x$,
\[
 q_r(\mu)=\max_x(\mathsf M\mu)_x,\qquad
 \Phi(\mu)=\langle\mu,\mathsf M\mu\rangle .
\]
Here $(\mathsf M\mu)_x$ lies between the masses of the closed $r$-ball and the open $2r$-ball at $x$. We have $0\le\Phi(\mu)\le q_r(\mu)\le1$.

\begin{lemma}\label[lemma]{lem:ballmasses}
For $0<\eta\le10^{-3}$ put $\lambda=C_G(r+\log(1/\eta))/\eta$, with $C_G$ sufficiently large. There is an equivariant map $\mu\mapsto\mathsf Y_\eta(\mu)$ to nonnegative vectors on $G$ of mass at most four, supported in the $4r$-neighbourhood of $\operatorname{supp}\mu$, such that
\begin{align}
 \|\mathsf M(\mathsf Y_\eta(\mu)-\mu)\|_\infty&\le 2\eta,\label{eq:masserror}\\
 \left(\sum_i|\dot{\mathsf Y}_{\eta,i}|^2/w_i\right)^{1/2}
 &\le C\lambda\|\mathsf M\dot\mu\|_\infty .\label{eq:hilb}
\end{align}
The weights $w_i=w_i(\mu)\ge0$ have sum at most $C$ independently of $r,\eta$. If $w_i=0$, then $\dot{\mathsf Y}_{\eta,i}=0$ and the corresponding summand in \eqref{eq:hilb} is defined to be zero. On each finite probability simplex the map is smooth. For fixed $r$ its derivatives of each fixed order in unit $\ell^1$ directions have $\ell^1$ norm bounded by a polynomial in $1/\eta$ independent of the simplex.
\end{lemma}

\begin{proof}
Choose a smooth nondecreasing function $\chi_1$ equal to zero on $(-\infty,1/2]$ and one on $[3/4,\infty)$. Set
\[
 f(t)=\chi_1(t/\eta)e^{\lambda(t-\eta)},\qquad f_{\rm odd}(t)=f(t)-f(-t).
\]
We take $\mathsf Y_\eta(\mu)=\mathbf y$ from the system
\begin{equation}\label{eq:masssystem}
 \mathbf y=f(z),\qquad z=\mathsf M v,\qquad
 v=f_{\rm odd}(z'),\qquad z'=\mathsf M(\mu-\mathbf y).
\end{equation}
For $\mathbf y\ge0$ the positive part of $v$ is bounded by $f(1)$ and supported where $\mathsf M\mu>\eta/2$. Thus $f(\mathsf M v)$ is supported within $4r$ of $\operatorname{supp}\mu$. Since $\mathsf M$ has row sums at most $e^{c_G r}$, the map preserves a large nonnegative box there. Brouwer's theorem gives a solution.

Write $s=(\mathbf y,v)$, $a=(z,z')$ and $a=\mathsf J s+(0,\mathsf M\mu)$, where $\mathsf J$ has off-diagonal blocks $\mathsf M,-\mathsf M$ and zero diagonal. Two solutions satisfy $\langle\Delta s,\Delta a\rangle=0$ by skew symmetry. Monotonicity makes each coordinate product nonnegative, forcing $\Delta s=0$. The same argument gives zero kernel for the homogeneous linearization. On each simplex one can use common finite neighbourhoods of radii $4r,6r$ for the two vectors. The implicit function theorem gives smoothness up to the faces, and uniqueness gives equivariance.

Let $\mathfrak m=\|s\|_1$. A nonzero component of $s$ requires $|a_i|>\eta/2$, and $z_i\ge\eta$ implies $\mathbf y_i=e^{\lambda(z_i-\eta)}$ by \eqref{eq:masssystem}. Consequently
\[
 \tfrac{\eta}{2}\mathfrak m\le\langle \mathbf y,z\rangle+\langle v,z'\rangle
     =\langle\mu,z\rangle\le\eta+\lambda^{-1}\log\max(1,\mathfrak m).
\]
Since $\lambda\eta\ge4$, $\mathfrak m\le4$ and hence $|z'_i|\le2\eta$, proving \eqref{eq:masserror}.

Let $D_f$ be diagonal with entries $d_i$ given by $f'(z_i)$ and $f_{\rm odd}'(z'_i)$ on the two blocks. Then $\operatorname{tr}D_f\le C\lambda$. Indeed, differentiating the exponentials contributes $\lambda\mathfrak m$. Each term from differentiating the cutoff is bounded by $C\eta^{-1}e^{-\lambda\eta/4}$. There are at most $10e^{c_G r}/\eta$ indices with $|a_i|>\eta/2$ since $\|a\|_1\le5e^{c_G r}$. Their total contribution is bounded by $C\lambda$ for our choice of $C_G$.

Whenever $u=D_f(\mathsf J u+b)$ we have, omitting zero weights,
\[
 S=\sum_i u_i^2/d_i=\langle u,b\rangle\le
  (\operatorname{tr}D_f\cdot S)^{1/2}\|b\|_\infty .
\]
For $u=\dot s$ we have $b=(0,\mathsf M\dot\mu)$. Taking $w_i=d_i/\lambda$ in the first block proves \eqref{eq:hilb}. A higher derivative $v_*$ satisfies $v_*=D_f\mathsf J v_*+e_*$ with $e_*$ determined by lower derivatives. Taking $u=v_*-e_*$, $b=\mathsf J e_*$ gives $\|v_*\|_1\le(1+C\lambda)\|e_*\|_1$. For fixed $r$ the number of indices with $|a_i|>\eta/2$ and the derivatives of the scalar functions there are polynomially bounded in $1/\eta$. Induction gives the assertion.
\end{proof}

By symmetry and \eqref{eq:masserror}, for any two finitely supported probabilities
\begin{equation}\label{eq:quadratic}
 \big|\langle\mathsf Y_\eta(\mu),\mathsf M\mathsf Y_\eta(\mu')\rangle-
                 \langle\mu,\mathsf M\mu'\rangle\big|\le10\eta .
\end{equation}
For a jump we have $\|\mathsf M(\delta_x-\delta_y)\|_\infty\le d_G(x,y)/r$, and $\lambda/r$ is bounded polynomially in $1/\eta$ independently of $r$.

\subsection{Transport along a moving interval}

Fix $0<\eta_*\le10^{-3}$, a large integer $L$ and $r=L^2$. Use radii $\varrho_j=2^{j-1}L/n$ for $1\le j\le j_*$, stopping at the largest $j$ with $\varrho_j\le1/32$. Let $\varphi$ be an even probability density supported on $[-1,1]$ and equal to the square of a smooth function. For the interior of a path $x$ put
\[
 \varphi_j(t)=\varrho_j^{-1}\varphi(t/\varrho_j),\qquad
 \mu_0(t)=\delta_{x(t)},\qquad \mu_j=\varphi_j*\mu_{j-1}\quad (1\le j\le j_*).
\]
For $1\le j<j_*$ we use
\[
 \mathbf y_j(t)=\mathsf Y_{\eta_j}(\mu_j(t)),\qquad
 \eta_j=\eta_* /(1+j)^2,\qquad \mathsf M_j=\mathsf M .
\]
At the last scale $\mathsf M_{j_*}$ is the identity. Take $f_*$ smooth with values in $[0,1]$, zero up to $q_{\rm c}$ and one from $q_0-\delta_q$ on. With $\mathcal N(v)>0$ smooth, $\mathcal N(v)\ge v$ and equality for $v\ge1$, set
\[
 \chi_g(t)=f_*\big((\mathsf M\mu_{j_*}(t))_g\big),\qquad
 (\mathbf y_{j_*}(t))_g=\chi_g(t)/\mathcal N\left(\sum_{g'}\chi_{g'}(t)\right).
\]
Since $\varrho_{j_*}>1/64$, $\|\mu_{j_*}'\|_1$ is uniformly bounded. Fix $\varrho_{j_*+1}=\varrho_*<1/32$ independent of $L,n,\eta_*$ so that each smoothed mass varies by less than $\delta_q$ over distance $2\varrho_*$. Put
\begin{equation}\label{eq:position}
 q(x)=q_r(\mu_{j_*}(-1/2)),\qquad
 \pi(x)=(\varphi_{j_*+1}*\mathbf y_{j_*})(-1/2).
\end{equation}
The maps $q,\pi$ are invariant and equivariant respectively, and continuous on closed simplices since each list involves finitely many centres. If $q(x)>q_0$, one smoothed mass exceeds $q_0-\delta_q$ on $[-1/2-\varrho_*,-1/2+\varrho_*]$, so $\pi(x)$ has mass one. Every centre $g$ in the support satisfies $(\mathsf M\mu_{j_*}(-1/2))_g>q_{\rm c}-\delta_q>1/2$. By~\cite[Lemma~4.3]{OAIbass} the support has diameter at most $4r$, so we may take $N_L=|B_G(1,\lceil4L^2\rceil)|$.

Take $\mathbb P_{j_*+1}=\delta_{-1/2}$ and $\mathbb P_j=\varphi_{j+1}*\mathbb P_{j+1}$ recursively. At scale $j$, given $u_0$ of law $\mathbb P_{j+1}$, let $u,v$ be conditionally independent with density $\varphi_{j+1}(u_0-\cdot)$. Both have marginal law $\mathbb P_j$. All these measures are supported in $(-1,0)$ since $\sum_j\varrho_j<1/8$. Differentiating in path cuts, define
\begin{equation}\label{eq:connection}
 \Theta_j=-\mathbf E\left\langle\int_v^u\ud \mathbf y_j(t)\,\ud t,\mathsf M_j\mathbf y_j(u)\right\rangle,\qquad
 \btheta=\tau\left(n\sum_{j<j_*} \Theta_j+n^{1+\nu}\Theta_{j_*}\right),\quad 0\le\tau\le1 .
\end{equation}

\begin{proposition}\label[proposition]{prop:transport}
Consider any concatenation of duration $2\le T\le T_*$ from $x$ to $x'$ in common group coordinates. Let $V_*$ bound the sum of the jump lengths on the initial path, at the point of concatenation and on the appended intervals. The transport $\rho$ in \eqref{eq:z} satisfies
\begin{equation}\label{eq:damp}
 \log\rho\le\tau\left(C_{T_*}\eta_* n+\frac{2V_*}{L}
 -c_0n\one_{\{\min(q(x),q(x'))\le q_0+2\delta_q\}}
 -c_1n^{1+\nu}\|\pi(x)-\pi(x')\|_2^2\right)
\end{equation}
for positive $c_0,c_1$ independent of $L,n,\eta_*$, with $c_1$ allowed to depend on $T_*$.
\end{proposition}
\begin{proof}
Translation gives $\ud\mathbf y_j(t)(\partial_s)=\mathbf y'_j(t)$, so $-\Theta_j(\partial_s)$ is the expectation of $\langle\mathbf y_j(u)-\mathbf y_j(v),\mathsf M_j\mathbf y_j(u)\rangle$. For $j<j_*$ the conditional mean of $\mu_j(u)$ is $\mu_{j+1}(u_0)$. Independence and \eqref{eq:quadratic} give
\[
 -\Theta_j(\partial_s)\ge
 \int\Phi(\mu_j)\,\ud\mathbb P_j-\int\Phi(\mu_{j+1})\,\ud\mathbb P_{j+1}-20\eta_j .
\]
Summation leaves the last average of $1-\Phi$ minus the first, up to $C\eta_*$.

At the first scale $1-\Phi(\mu_1(t))$ is at most the variation on $[t-\varrho_1,t+\varrho_1]$ divided by $r$. Each jump contributes for a time of at most $2\varrho_1$, so after integration the first scale contributes at most $2n\varrho_1 V_*/r=2V_*/L$. At an endpoint with $q\le q_0+2\delta_q$, the last average of $\Phi$ stays below $q_0+3\delta_q<4/5$ for time $\varrho_*$ by \eqref{eq:position} and $\Phi\le q_r$. Hence we may take $c_0=\varrho_*/5$.

At $j_*$ the expectation is the variance of $\mathbf y_{j_*}(u)$ with mean $\pi_s$ on the moving interval. Differentiating the translating density and subtracting the mean gives
\[
 \|\pi_s'\|_2^2\le
 \left(\int_{\varphi_{j_*+1}>0}
       \frac{(\varphi_{j_*+1}')^2}{\varphi_{j_*+1}}\right)
 (-\Theta_{j_*}(\partial_s)).
\]
The integral is finite by the choice of $\varphi$. Integrating from $0$ to $T$ and using $\|\pi_T-\pi_0\|_2^2\le T_*\int_0^T\|\pi_s'\|_2^2\,\ud s$ proves the estimate.
\end{proof}

\subsection{Curvature}

For an absolute cut $v_i$ let $\ell_i=1+d_G(x(v_i-),x(v_i+))$, taking zero jump at the final time coordinate. We use the decomposition of curvature in \eqref{eq:z}.

\begin{proposition}\label[proposition]{prop:curvature}
The family in \eqref{eq:connection} is regular in the sense of \cref{def:regularity}, with bounds polynomial in $n$ for fixed $L,\eta_*$. We have
\begin{equation}\label{eq:beta}
 |(\beta_s)_i|\le C_L n^{1+\nu},\qquad
 \left|\left(\int_{t_{j-1}}^{t_j}\beta_s\,\ud s\right)_i\right|
 \le C_L n^{1+\nu}u_j .
\end{equation}
For each $\epsilon>0$, first $L$ and then $n$ can be taken sufficiently large, with $\eta_*$ fixed, so that for every set $F$ of $k$ coordinates, $k$ even, and arbitrary times,
\begin{equation}\label{eq:curv}
 \left|[\ud v_F]\bar\Omega_{s_1}\cdots\bar\Omega_{s_{k/2}}\right|
 \le \big(C\epsilon n^{3/4}k^{1/4}\big)^k\prod_{i\in F}\ell_i .
\end{equation}
Here $[\ud v_F]$ extracts the coefficient of the ordered monomial, and $C_L$ may also depend on $\eta_*$.
\end{proposition}

\begin{proof}
The derivative of the smoothed probability in absolute coordinates is
\begin{equation}\label{eq:jump}
 \partial_{v_i}\mu_j(t)
 =(\varphi_j*\cdots*\varphi_1)(t-v_i)
       \big(\delta_{x(v_i-)}-\delta_{x(v_i+)}\big).
\end{equation}
The convolution is bounded by $C/\varrho_j$ and supported within $2\varrho_j$ of the cut. When two cuts coincide, the differences of point masses in \eqref{eq:jump} telescope. Equal neighbouring labels give zero, so the derivatives agree on faces. Each difference has norm at most two. Differentiation of densities and \cref{lem:ballmasses} therefore give polynomial bounds in $n$ for fixed $L,\eta_*$ and derivative order, independently of the number of cuts. At the last scale the centres $g$ with $(\mathsf M\mu_{j_*}(t))_g>q_{\rm c}$ lie in a single $4r$-ball. In particular
\[
 \int\|\partial_{v_i} \mathbf y_j(t)\|_1\,\ud t+
 \varrho_j\sup_t\|\mathbf y'_j(t)\|_1\le C_L(1+j)^C ,
\]
with the polynomial in $j$ unnecessary at $j_*$. Equivariance of the vectors gives invariance of the connection.

The exterior derivative of $\Theta_j$ pairs two copies of $\ud\mathbf y_j$ alternately via $\mathsf M_j$ and the kernel
\[
 \begin{aligned}
 \mathcal K_j(t,u)=\iint &\bigl(\one_{\{v<t<u\}}-\one_{\{u<t<v\}}\bigr)\\[-2pt]
                &{}\cdot
  \varphi_{j+1}(u_0-u)\varphi_{j+1}(u_0-v)\,\ud v\,\ud\mathbb P_{j+1}(u_0).
\end{aligned}
\]
This kernel vanishes for $|u-t|>2\varrho_{j+1}$ and is bounded by the marginal density of $u$, hence by $\|\varphi_{j_*+1}\|_\infty$. Contraction replaces one cut derivative by a time derivative. For fixed $t$, integration over $|u-t|\le2\varrho_{j+1}$ supplies a factor $4\varrho_{j+1}$, and $\varrho_{j+1}/\varrho_j$ is bounded. Summing gives $C_L(n(1+\log n)^C+n^{1+\nu})$, proving \eqref{eq:beta}. Differentiated densities give the same regularity for pullbacks and contractions.

To apply \eqref{eq:exterior} at different times, we represent each cut by a vector independent of time. We use absolute coordinates on the full concatenation and extend the labels constantly at both ends. We take the weights $w_{j,g}(t)$ of \cref{lem:ballmasses} at $\mu_j(t)$ for $j<j_*$ and $w_{j_*,g}(t)=\one_{\{(\mathsf M\mu_{j_*}(t))_g>q_{\rm c}\}}$. In $L^2(\R\times G,w_{j,g}(t)\,\ud t)$ with summation in $g$, let $\Xi_{ij}(t,g)=\partial_{v_i}\mathbf y_j(t)_g/w_{j,g}(t)$, zero for zero weight. By \eqref{eq:hilb}, \eqref{eq:jump} and the $1/r$ Lipschitz bound,
\[
 \|\Xi_{ij}\|\le C_{G,\eta_*}(1+j)^C\ell_i/\sqrt{\varrho_j}\quad(j<j_*),
 \qquad \|\Xi_{i j_*}\|\le C_L\ell_i .
\]
The translated kernel $\mathcal K_j$ paired with $\mathsf M_j$ and antisymmetrized represents the fixed-time part of $\ud\Theta_j$ on these vectors. For $j<j_*$ it has Hilbert--Schmidt norm at most $C\sqrt{\varrho_{j+1}}$, since $\sum_g w_{j,g}(t)\le C$ and the support in $(t,u)$ has area $O(\varrho_{j+1})$. At $j_*$ the bound $\sum_g w_{j_*,g}(t)\le N_L$ gives norm at most $C_L$.

On the orthogonal sum, divide these kernels by $a_j=(1+j)\sqrt{\varrho_{j+1}}$ for $j<j_*$ and $a_{j_*}=C_L$ at the last scale. Including $\tau$ gives uniformly bounded Hilbert--Schmidt norms since $\sum_j(1+j)^{-2}<\infty$. The vectors $\Xi_i$ representing $\bar\Omega_s$ have components $\sqrt{na_j}\,\Xi_{ij}$, with an additional factor $n^{\nu/2}$ at $j_*$. Thus
\[
 \|\Xi_i\|^2\le\ell_i^2\big(C_{G,\eta_*}n^{3/2}L^{-1/2}
                              +C_L n^{1+\nu}\big)
\]
by convergence of $\sum_j(1+j)^C2^{-j/2}$. Since $\nu<1/2$, large $L$ and then large $n$ give $\|\Xi_i\|\le\epsilon n^{3/4}\ell_i$. Now \eqref{eq:exterior} gives \eqref{eq:curv}.
\end{proof}

\section{Proof of the kernel estimates}\label{sec:estimates}

\begin{proof}[Proof of \cref{prop:estimates}]
The finitely many families have common bounds by \cref{def:words,lem:calculus}. Constants $C_L$ may depend on $\eta_*$. For a word of length $m$ we first bound the coefficient on a set $F$ of $k$ coordinates after removing both transports. For fixed $\eta_*,\zeta>0$, sufficiently large $L$ and then sufficiently large $n$, this bound is
\begin{equation}\label{eq:coefficient}
 C^{m+1}e^{o(n)}(\zeta n)^k(1+k/n)^{k/4}\prod_{i\in F}\ell_i,
 \qquad k\le m+c',
\end{equation}
with $C$ independent of $\eta_*,\zeta,L$ and $o(n)$ uniform in the word length $m$ and both initial rows.

For fixed-time curvature this follows from \eqref{eq:curv} with $C\epsilon\le\zeta$. The other factors are $\ud t_i\wedge\beta_{t_i}$ and integrals of $\beta_s$ over distinct intervals. For $d$ factors of one kind on one path, \eqref{eq:beta} and Hadamard's inequality give the common determinant bound $(C_L n^{1+\nu}\sqrt d)^d$, multiplied in the integral case by $\prod_{i=1}^d u_{j_i}\le(T_*/d)^d$. Dividing by the corresponding factors of \eqref{eq:coefficient} leaves at most
\[
 \left(\frac{C_L n^{1+\nu}\sqrt d}{(\zeta n)^2\sqrt{1+2d/n}}\right)^d
 \le (C_{L,\zeta}n^{\nu-1/2})^d,\qquad
 \left(\frac{C_LT_*n^\nu}{\zeta\sqrt d}\right)^d
 \le\exp\big(O_{L,\zeta,T_*}(n^{2\nu})\big),
\]
respectively. The first denominator counts the $d$ distinct prescribed time differentials as well as the $d$ determinant coordinates. The second bound is uniform in $d$ by maximization, and $2\nu<1$.

There are at most $C^{m+1}$ ways to distribute the coordinates among the types of factors and expand the two terms of each curvature. In normal form there are only boundedly many derivatives and factors of $\btheta$. By \cref{prop:curvature} and the logarithmic derivative after \eqref{eq:KL}, their contribution is at most $C_{L,\zeta}(1+n+m)^{N'}$ with $N'$ independent of $L$, hence bounded by $e^{o(n)}C^{m+1}$. The weight bound gives $k\le m+c'$.

Let $I_1,I_2$ be the initial monomials and $I'_1,I'_2$ the monomials on $h^{-1}x',y'$. We extract one time differential per interval except at the $m_{KL}$ occurrences of $K,L$. There $\ud u_i=0$ identifies $\ud t_i$ with $\ud t_{i-1}$, with $\ud t_0=0$. The remaining triangular change has determinant one. In a nonzero term the coefficient form and the pullbacks of $I'_1,I'_2$ together supply the $m-m_{KL}$ time differentials and precisely the initial differentials in $I_1,I_2$. Thus
\begin{equation}\label{eq:degreecount}
 k=m-m_{KL}+|I_1|+|I_2|-|I'_1|-|I'_2|.
\end{equation}
The two final unit intervals contain at most $m$ cuts in all, giving at most $2^m$ pairs of monomials. Expanding the wedges of $\ud t_i-\ud T_\xi$ gives at most $(m+1)^2 2^m$ terms, since $\ud T_\xi$ can occur at most once per path. The initial monomials are fixed, and each time differential has at most $1+m_{KL}$ preimages before identification. Since $m_{KL}$ is bounded, the total number of choices grows at most exponentially in $m$.

By \eqref{eq:degreecount} the change of basis \eqref{eq:Z} reduces $(\zeta n)^k$ to $(\zeta n)^{m-m_{KL}}\le(\zeta n)^m$. Write $V_0=V(x)+V(y)$. Each jump occurs at most once in $\prod_{i\in F}\ell_i$, so the product is bounded by $C_\kappa^{m+c'}e^{\kappa(V_0+2\Lambda)/2}$. With \eqref{eq:endV} and \eqref{eq:damp}, the total variation exponent for $2/L\le\kappa/2$ is at most
\[
 (\kappa/2+2/L)(V_0+2\Lambda)+\kappa(2\Lambda-V_0)\le4\kappa\Lambda .
\]
Thus \eqref{eq:coeff} permits an extra weight $e^{\kappa_0\Lambda/2}$ in \eqref{eq:abssum}, since $4\kappa+\kappa_0/2\le\kappa_0$.

The estimate is uniform in the two initial rows, hence bounds the product of row suprema. Using $T_*^m/m!$ for the volume and $k\le m+c'$, the weighted sum at length $m\ge1$ is bounded by
\begin{equation}\label{eq:length}
 \exp\big(o(n)+2C_{T_*}\eta_* n\big)
 \left(\frac{C'\zeta n}{m}(1+m/n)^{1/4}\right)^m ,
\end{equation}
with $C'$ independent of $\eta_*,\zeta,L$. Up to $m=n$ the powers in parentheses sum to at most $\exp(C''\zeta n)$ by the exponential series. For $m\ge n$ the base is at most $2C'\zeta(n/m)^{3/4}$.

For $\gamma=c_0/1000$ we choose $\eta_*,\zeta$ so that $2C_{T_*}\eta_*+C''\zeta<\gamma/2$ and $2C'\zeta<1/2$, then fix $L$ as above and $N=N_L$. Convergence is uniform for fixed $n$, with total at most $e^{\gamma n}$ for large $n$. The tails for $m>n^2$ and $\Lambda>n^2$ are bounded by $e^{\gamma n}2^{-n^2}$ and $e^{\gamma n-\kappa_0 n^2/2}$ respectively. This proves~(i).

Under \eqref{eq:bad} one transport in \eqref{eq:damp} gains a factor $\exp(-\min\{c_0n,c_1n^{1+\nu/2}/4\})=e^{-c_0n}$ for large $n$, proving (ii).
\end{proof}

\subsection*{AI Declaration}
The proof was discovered by OpenAI's GPT-6.3 Astra under the direction of the author. The manuscript and the Lean formalization were written by Anthropic's Claude Opus~5.5. The author takes full responsibility for the content.

\end{document}